\documentclass[10pt]{article}
\usepackage[letterpaper,textwidth=6.5in,textheight=9.1in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,xurl}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Tighter Bounds for the Steiner Tree Bidirected Cut Relaxation},
  pdfauthor={Jing Qian}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\theoremstyle{definition}
\newtheorem{example}{Example}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\MST}{\mathrm{MST}}
\newcommand{\Hinf}{H_\infty}
\newcommand{\Dst}{D_*}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\amax}{a_{\max}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\pos}[1]{\left(#1\right)^{+}}
\newcommand{\clip}[1]{\left[#1\right]_0^{T}}
\newcommand{\len}{\operatorname{len}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Kfrac}{\frac{8333333341666668}{5314061463505175}}
\newcommand{\Lfrac}{\frac{7999999930396048}{6436689253918177}}
\newcommand{\Nfrac}{\frac{2499999503248773632734610847777}{2011465054785659562090193750000}}
\newcommand{\file}[1]{\texttt{#1}}

\title{\Large\bfseries Tighter Bounds for the Steiner Tree\\ Bidirected Cut Relaxation:\\[3pt]
\large Below $\pi/2$ for MST-Optimal Instances and the Hypergraphic Relaxation,\\ and a $1.242874$ Lower Bound}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. The companion exact-arithmetic verifier \texttt{verify\_bcr\_a2.py}, certificate files \texttt{prices.txt}, \texttt{routes.txt}, and \texttt{example.txt} (approximately $38$~MB, also archived on Zenodo), and a pure-kernel Lean~4.36.0 formalization of the combinatorial framework and certified instances (\texttt{lean4/}, $9$ files, $4{,}274$ lines, zero \texttt{sorry}) are available at \url{https://github.com/Civitasmass/steiner-bcr-bounds}.}\\
\normalsize Independent Researcher}
\date{January 5, 2027}

\begin{document}
\maketitle

\begin{abstract}
We narrow the known range of the integrality gap of the bidirected cut relaxation (BCR) for the undirected Steiner tree problem from both sides. Let $B$ and $\Hinf$ denote the optima of BCR and of the hypergraphic relaxation. We prove that for every finite instance and every number of terminals, $\Hinf\le K B$, where $K=\Kfrac<1.56816654<\pi/2$. In particular $\OPT\le K B$ whenever a minimum spanning tree on the terminals is an optimal Steiner tree. This goes below the bound $12/7$ of Paschmanns and Traub, which they showed to be the limit of moat growing with merge plans. Both statements follow from one comparison theorem for terminal pseudoultrametrics that minorize all Steiner connection costs. The dual solution is built from fractional \emph{connector masses} whose sum at every point of the graph is at most one, and from prices accumulated across scales by a linear differential equation with a symmetric decay rate. The functions driving this equation are certified in exact arithmetic by Bernstein tables that apply in every dimension.

On the lower side, we construct a family of finite MST-optimal instances showing that $\sup \OPT/B\ge\Lfrac>1.24287496$, and hence the same for $\sup \Hinf/B$. This improves upon the $6/5$ bound of Vicari and the more recent simplex-embedding lower bounds of $1.22291$ by Vats and $1.22809$ by Chiang. Each vertex carries a complementary, superadditive set function built from weights on monotone self-dual Boolean rules, which forces $\OPT$ to equal the terminal MST cost. A feasible BCR solution is certified by a multicommodity flow that is balanced per symmetry orbit and expanded over all relabelings of the terminals. An instance with $10^8$ terminals has gap above $1.24287493$.
\end{abstract}

\section{Introduction and overview}\label{sec:intro}

In the Steiner tree problem one is given a finite undirected graph with nonnegative edge lengths and a set $R$ of terminals, and one seeks a tree of minimum length $\OPT$ that connects $R$. The \emph{bidirected cut relaxation} replaces every edge by two opposite arcs of the same length, picks a root terminal, and buys fractional arc capacities so that every vertex set containing a terminal but not the root has outgoing capacity at least one. We write $B$ for its optimum. The relaxation has polynomially many variables and is exact when every vertex is a terminal, yet its integrality gap $\sup\OPT/B$ has resisted determination for decades. Rajagopalan and Vazirani~\cite{RV99} recorded the conjecture that the gap is close to $1$ and proved the bound $3/2$ for quasi-bipartite graphs, in which no two Steiner vertices are adjacent. Chakrabarty, Devanur, and Vazirani~\cite{CDV11} improved this to $4/3$ through a geometric reformulation of the BCR dual as an embedding into a simplex, and reported the early lower bound $8/7$ due to Goemans and to Skutella.

For general graphs the upper bound stood at $2$ until Byrka, Grandoni, and Traub~\cite{BGT24} proved $1.9988$ by a moat-growing construction of dual solutions. Paschmanns and Traub~\cite{PT26} lowered the general bound to $1.898$, and in a companion paper~\cite{Qian27bcr173} we push the general bound below $1.73$ using layered directed cut growth. Paschmanns and Traub~\cite{PT26} also singled out \emph{MST-optimal} instances, those in which a minimum spanning tree on the terminals in the metric closure is an optimal Steiner tree, and proved the bound $12/7\approx1.7143$ there. They showed that $12/7$ is the exact limit of their whole class of moat-growing dual solutions, and concluded that significantly different techniques would be needed to go further. Finally, they showed that the worst-case ratio $\Hinf/B$ between the hypergraphic relaxation and BCR equals the integrality gap of BCR on MST-optimal instances. The hypergraphic relaxation, which buys fractional full components, underlies the $(\ln 4+\varepsilon)$-approximation of Byrka, Grandoni, Rothvo\ss, and Sanit\`a~\cite{BGRS13} and has integrality gap at most $\ln 4$~\cite{GORZ12}, but it has exponentially many variables; a recent preprint of Li, Zeng, Zhang, and Zhang~\cite{LZZZ26} claims an improved $1.288$-approximation. For the related Steiner forest problem, recent preprints by Lu and An~\cite{LA26} and by Alimi, Byrka, and {\L}ukasiewicz~\cite{ABL26} establish integrality gaps below $2$ for the bidirected cut relaxation. On the lower side, after the $8/7$ bound~\cite{RV99,CDV11}, the integrality gap of BCR was raised to $36/31\approx1.161$~\cite{BGRS13} and $6/5$~\cite{Vic20} (the latter also for $\Hinf/B$), and recently to $1.22291$ by Vats~\cite{Vats26} and $1.22809$ by Chiang~\cite{Chiang26}.

\subsection{Results}

Our first result is a comparison between $B$ and an arbitrary ultrametric minorant of Steiner costs. Write $c(E)$ for the minimum cost of a tree connecting a nonempty set $E\subseteq R$. For a pseudoultrametric $p$ on $R$ write $V_p(E)$ for the cost of a minimum spanning tree of $E$ under $p$. Let $\Dst$ be the bottleneck distance on $R$, the largest ultrametric below the graph distances (Section~\ref{sec:prelim}).

\begin{theorem}[Upper bound]\label{thm:upper}
Let a finite undirected Steiner tree instance with nonnegative edge lengths be given, and let $p$ be a pseudoultrametric on its terminal set $R$ such that $c(E)\ge V_p(E)$ for every nonempty $E\subseteq R$. Put $Q=\max(p,\Dst/2)$ pointwise. Then
\[
V_Q(R)\;\le\;K\,B,\qquad K=\Kfrac\;<\;1.56816654\;<\;\frac{157}{100}\;<\;\frac{\pi}{2}.
\]
Consequently, for every number of terminals:
\begin{enumerate}
\item[(i)] if the instance is MST-optimal, then $\OPT\le K B$;
\item[(ii)] for every instance, $\Hinf\le K B$.
\end{enumerate}
In particular $\OPT<(\pi/2)B$ in (i) and $\Hinf<(\pi/2)B$ in (ii) whenever $B>0$.
\end{theorem}

The decimal $1.56816654$ is $K$ rounded up in the eighth place; the expansion of $K$ begins $1.568166533055\ldots$. The bound removes about one fifth of the excess over $1$ left by $12/7$. The constant $\pi/2$ is a natural landmark for the method: if prices are accumulated without the decay mechanism introduced below, the underlying differential inequality forces a ratio of at least $\pi/2$ already for two interacting masses (Appendix~\ref{app:pi}).

Theorem~\ref{thm:upper} is an existence statement about dual solutions of BCR. It gives no rounding algorithm. The connector costs that enter the construction are themselves Steiner tree optima, and one smoothing parameter $\lambda$ is obtained nonconstructively by compactness. The latter is inessential: as Remark~\ref{rem:direct} explains, the construction also works directly without smoothing.

\begin{theorem}[Lower bound]\label{thm:lower}
The supremum of $\OPT/B$ over finite undirected Steiner tree instances, already over MST-optimal instances, satisfies
\[
\sup\frac{\OPT}{B}\;\ge\;\Lfrac\;=\;1.242874964878\ldots\;>\;1.24287496 .
\]
The same lower bound holds for $\sup \Hinf/B$. For $n=10^8$ terminals there is an explicitly described finite MST-optimal instance with
\[
\frac{\OPT}{B}\;\ge\;\Nfrac\;=\;1.242874937002\ldots\;>\;1.24287493 .
\]
\end{theorem}

The explicit finite bound \eqref{eq:finite} exceeds $6/5$ from $n=75$ on, $1.22291$ from $n=149$ on, $1.22809$ from $n=198$ on, $1.2425$ from $n=7444$ on, and $1.2428$ from $n=37195$ on. Table~\ref{tab:compare} places both theorems among prior and companion bounds.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
Quantity & Bound & Value & Source\\
\midrule
$\OPT/B$, general & upper & $1.9988$ & Byrka, Grandoni, Traub~\cite{BGT24}\\
$\OPT/B$, general & upper & $1.898$ & Paschmanns, Traub~\cite{PT26}\\
$\OPT/B$, general & upper & $<1.73$ & Qian~\cite{Qian27bcr173} (companion paper)\\
$\OPT/B$, MST-optimal; $\Hinf/B$ & upper & $12/7\approx1.7143$ & Paschmanns, Traub~\cite{PT26}\\
$\OPT/B$, MST-optimal; $\Hinf/B$ & upper & $<1.56816654$ & Theorem~\ref{thm:upper}\\
\midrule
$\OPT/B$ & lower & $8/7\approx1.1429$ & reported in~\cite{RV99,CDV11}\\
$\OPT/B$ & lower & $36/31\approx1.1613$ & Byrka et al.~\cite{BGRS13}\\
$\OPT/B$; $\Hinf/B$ & lower & $6/5=1.2$ & Vicari~\cite{Vic20}\\
$\OPT/B$ & lower & $1.22291$ & Vats~\cite{Vats26}\\
$\OPT/B$; $\Hinf/B$ & lower & $1.22809$ & Chiang~\cite{Chiang26}\\
$\OPT/B$; $\Hinf/B$ & lower & $>1.24287496$ & Theorem~\ref{thm:lower}\\
\bottomrule
\end{tabular}
\caption{Known bounds on the integrality gap of BCR and on the ratio $\Hinf/B$, compared with this paper.}\label{tab:compare}
\end{table}

\subsection{Why cross-height pricing with decay goes below \texorpdfstring{$12/7$}{12/7}}\label{sec:why-upper}

\paragraph{The obstruction for moat growing.}
A moat-growing algorithm raises, at each time $a$, one dual variable around each cluster of terminals. The raised set is everything reachable from the cluster through tight arcs. Membership of a vertex in a moat is binary, and when several clusters meet at a Steiner vertex before they are merged, they pay jointly for the arcs leaving that vertex. Those arcs then become tight at several times unit speed, and each moat reaches far beyond distance $a$. Paschmanns and Traub control this acceleration with an invariant of the form $c(\mathcal{K})\le \mathrm{drop}(X)+a$, where $\mathcal{K}$ connects a terminal set $X$ to the reached vertex and $\mathrm{drop}(X)$ is the saving in the terminal MST from contracting $X$. Their lower-bound construction shows that no choice of merge times lets this binary process certify more than $7/12+\varepsilon$ of the MST cost on suitable instances~\cite{PT26}.

\paragraph{Fractional masses.}
We keep the same geometric quantity, the excess of a connection cost over the saving it buys, and turn it into a fractional weight. Fix a point $\xi$ of the graph and a scale, or \emph{height}, $a>0$. For each cluster $C$ of terminals at that height let
\[
u_C(\xi)=\min_{\varnothing\ne E\subseteq C}\bigl(c_\xi(E)-V_p(E)\bigr),\qquad x_C(\xi,a)=\pos{1-u_C(\xi)/a},
\]
where $c_\xi(E)$ is the cost of connecting $E$ through $\xi$. The mass $x_C$ measures how strongly $\xi$ belongs to $C$ at height $a$. Because the connectors of $m$ different clusters can be joined at $\xi$, the hypothesis $c\ge V_p$ forces $\sum u_C\ge (m-1)a$ and therefore $\sum_C x_C\le 1$. A point shared by many clusters is thus shared fractionally. There is no acceleration: however many clusters meet, the total mass at a point never exceeds the mass at a terminal. Each positive mass obeys two universal laws, $a\,\partial_a x_C=1-x_C$ as the height grows and $|a\,\partial_\xi x_C|\le 1$ as $\xi$ moves along an edge, and when clusters merge the mass of the parent is at least the sum of the masses of its children.

\paragraph{Prices instead of moats.}
We assign to every point $\xi$ a vector of prices, one coordinate for each branch of the cluster hierarchy. The price of a branch accumulates while the height runs through the interval on which the branch exists. At a terminal the mass on its own branch is always one, so terminal prices are proportional to branch lengths. If the price vector varies along edges with a controlled Lipschitz constant in the norm $N(v)=\max_J|\sum_{j\in J}v_j|$, then the superlevel sets of its coordinates form a feasible dual solution of BCR (Lemma~\ref{lem:pack}). Sets coming from different branches may cross freely on Steiner vertices. The whole problem reduces to designing functions on the simplex $\{x\ge0:\sum x_i\le1\}$ that work in every dimension.

\paragraph{Cross-height accumulation and symmetric decay.}
The simplest design integrates a price rate $G(x)$ over heights and tracks its spatial variation by a budget $W(x)$. Comparing the two universal laws gives the sufficient condition $\sum_j|\partial_j G_J|\le\sum_j(1-x_j)\partial_j W$ for every subset $J$. The critical configuration is the interior of a path between two terminals, where the two masses move in opposite directions and together equal one. In that two-mass problem the best achievable ratio is exactly $\pi/2$ (Appendix~\ref{app:pi}).

We add a coupling across heights. All accumulated prices, including those of branches that have already merged, decay at a common rate $h(x)\ge0$ per unit of logarithmic height:
\[
\frac{dP}{da}=G(x)-\frac{h(x)}{a}\,P .
\]
Decay helps in one way and costs in another. It shrinks the spatial variation $Y$ inherited from lower heights, which adds $hW$ to the budget. But a spatially varying decay rate creates new variation proportional to the prices $U$ already stored, so the condition becomes
\[
\sum_j\Bigl|\partial_j G_J-\frac{U}{a}\,\partial_j h\Bigr|\;\le\;\sum_j(1-x_j)\,\partial_j W+hW .
\]
Three features make the trade favorable. First, $h$ is symmetric in the masses. At a point with two equal masses its partial derivatives coincide, whereas the partial derivatives of a single output $G_1$ typically have opposite signs. A common shift then decreases one absolute value and increases the other, so much of the cost cancels while the gain $hW$ is kept in full. Second, the stored amount $U/a$ is confined to an interval $[0,M]$ by a second envelope $M$, and by convexity it suffices to test the two endpoints. Third, on the one-mass axis we need $h=0$ at the saturated endpoint to preserve terminal prices, and there the budget vanishes, which forces $h'=0$ as well. In the certified solution the decay is negligible on the axis and is concentrated on configurations with several comparable masses, with coefficients near $0.14$ when two comparable masses fill the simplex.

\paragraph{One certificate for all dimensions.}
The functions $G$, $W$, and $h$ are expectations over $d$ independent draws from the normalized mass vector, with values given by Bernstein polynomials in the total mass. Every differential inequality, in every dimension, becomes an average of inequalities indexed by count vectors. A mass that receives no draw contributes one extra, decoupled inequality, so a finite table covers arbitrarily many masses. To reach high angular resolution we raise the degree in stages from $d=12$ to $d=297$ and refine only count vectors with few occupied slots; a locality argument shows that very few inequalities need to be rechecked (Section~\ref{sec:cert}).

\subsection{Why Boolean transfers on symmetrized orbits go above \texorpdfstring{$1.22809$}{1.22809}}\label{sec:why-lower}

\paragraph{Potentials that forbid cheap Steiner trees.}
A lower-bound instance needs a cheap fractional solution and a proof that no integral tree is cheap. Chakrabarty, Devanur, and Vazirani~\cite{CDV11} observed that in the $\ell_1$ metric, points on or above a simplex cannot shorten the spanning tree of its corners; Vicari~\cite{Vic20} built the $6/5$ instances from integer points of total weight $s$ and $s+1$ joined by unit increments, and subsequent simplex constructions by Vats~\cite{Vats26} and Chiang~\cite{Chiang26} pushed the lower bound to $1.22291$ and $1.22809$. We isolate the property behind such lower bounds. Attach to each vertex $v$ a set function $f_v$ on terminal labels with values in $[0,T]$, such that $f_v(S)+f_v(S^c)=T$ and $f_v$ is superadditive on disjoint sets, and let every edge be at least as long as the sup distance between the potentials of its ends. If terminal $i$ carries $f(S)=T\one_{i\in S}$, a one-line telescoping argument shows that every Steiner tree costs at least $T(n-1)$ (Lemma~\ref{lem:tree}).

\paragraph{A richer supply of potentials.}
We generate potentials from nonnegative weights on labels and on monotone self-dual Boolean rules $\chi_j$, such as majority of three or five labels:
\[
f(S)=\clip{2x(S)+2\textstyle\sum_j m_j\chi_j(S)-\alpha},\qquad \alpha=\textstyle\sum_i x_i+\sum_j m_j-s\ge0,\qquad T=2s.
\]
With ordinary weights only and before clipping, the sup distance is the $\ell_1$ distance, which recovers the above-simplex geometry. Two new kinds of moves appear. Clipping makes it cheap to raise $k\ge3$ weights at once: the cost is $(k-2)w$ instead of $kw$. Boolean rules allow \emph{transfers} in which one unit of rule weight is exchanged for two units at cost $w$. The basic example is a center carrying majority of $\{i,j,k\}$, which lies at distance $w$ both from the base point and from each of the three points with two of $i,j,k$ incremented, although those three points are $2w$ apart. Such a center is a crossroads at which several commodities can share capacity. Moving majorities, pairs of overlapping majorities, five-way majorities, and weighted voting rules extend this repertoire; in the final certificate about $35\%$ of the cost is spent on edges that involve a Boolean rule.

\paragraph{Routing by orbits.}
A fractional BCR solution is certified by a multicommodity flow in which each commodity may use the full capacity of every arc, since each cut needs to carry only one commodity out. We describe the flow by local patterns on at most $19$ abstract positions and balance it per orbit of (vertex, commodity) pairs under relabeling of terminals. Expanding every pattern over all injections into $n$ labels yields an exactly balanced symmetric flow of cost $nF$, where $F\approx 0.8046\,T$. Flow that arrives at a vertex for a label foreign to it is drained to the root along a single shared arc, at total cost $O(T)$. Because balances are kept per orbit, the design can use supports of up to $18$ labels and a fine grid of radius $s=480$, far beyond the supports of size at most three handled by the explicit analysis in~\cite{Vic20}. The resulting graphs are enormous but finite, and every quantity that enters the bound is computed in exact integer arithmetic from the list of patterns.

\subsection{Organization}
Section~\ref{sec:prelim} fixes definitions. Section~\ref{sec:mass} introduces connector masses and the conversion of prices into dual solutions. Section~\ref{sec:price} develops cross-height pricing, the smoothing of the decay rate, and the integration argument. Section~\ref{sec:cert} proves that the Bernstein certificate implies the required inequalities in all dimensions. Section~\ref{sec:cons} derives the two consequences. Sections~\ref{sec:bool} and~\ref{sec:route} prove Theorem~\ref{thm:lower}. Section~\ref{sec:end} describes the verification and lists open questions. Appendix~\ref{app:pi} explains the role of $\pi/2$.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Instances.}
An instance is a finite connected undirected graph with vertex set $\cV$, nonnegative edge lengths, and a nonempty terminal set $R\subseteq\cV$. Parallel edges are allowed. We write $\dist$ for shortest-path distance and regard the graph as a metric length space, so that a point $\xi$ may lie in the interior of an edge. For nonempty $E\subseteq R$, $c(E)$ is the minimum length of a tree in the graph connecting $E$, and $\OPT=c(R)$. For a point $\xi$, $c_\xi(E)$ is the minimum length of a tree connecting $E\cup\{\xi\}$, where $\xi$ may be inserted as a subdivision vertex. Subdividing edges does not change $c(E)$, since unused ends of subdivided edges can be pruned and subdivision vertices of degree two suppressed. We write $\MST$ for the cost of a minimum spanning tree on $R$ with edge lengths $\dist$, and call the instance \emph{MST-optimal} if $\OPT=\MST$~\cite[Definition~1.2]{PT26}.

\paragraph{The bidirected cut relaxation.}
Fix a root $o\in R$. Replace each edge $\{u,v\}$ by arcs $(u,v)$ and $(v,u)$ of the same length. BCR minimizes $\sum_{e}\len(e)\,\kappa_e$ over capacities $\kappa\ge0$ on arcs, subject to $\kappa(\delta^+(S))\ge1$ for every $S\subseteq\cV\setminus\{o\}$ with $S\cap R\ne\varnothing$, where $\delta^+(S)$ is the set of arcs leaving $S$. Its optimum is $B$. The value does not depend on the choice of root~\cite{CDV11,PT26}; we use only weak duality for a fixed root. Thus if $\omega_S\ge0$ are weights on such sets with $\sum_{S:\,e\in\delta^+(S)}\omega_S\le\len(e)$ for every arc $e$, then $\sum_S\omega_S\le B$.

\paragraph{The hypergraphic relaxation.}
A directed component is a pair $(E,v)$ with $E\subseteq R$, $|E|\ge2$, and exit $v\in E$; its cost is $c(E)$. It covers a set $S$ if $E\cap S\ne\varnothing$ and $v\notin S$. The value $\Hinf$ is the minimum of $\sum c(E)\,\kappa_{E,v}$ over $\kappa\ge0$ such that every nonempty $S\subseteq R\setminus\{o\}$ receives total coverage at least one. This is the formulation used in~\cite[Section~8]{PT26}. The usual definition~\cite{BGRS13,GORZ12} admits only full components, trees whose leaves are exactly the terminals they connect. The two values agree. A full component on $E$ costs at least $c(E)$. Conversely, take a minimum tree connecting $E$, orient it toward $v$, and split it at every terminal, including terminals outside $E$ that it passes through. Each piece is a full component whose exit is its terminal closest to $v$. If $(E,v)$ covers $S$, follow the path from a terminal of $E\cap S$ to $v$; the first piece that leaves $S$ covers $S$. The total cost is unchanged. The dual of this linear program asks for weights $\zeta_S\ge0$ on nonempty $S\subseteq R\setminus\{o\}$ maximizing $\sum_S\zeta_S$ subject to $\sum_{S\text{ covered by }(E,v)}\zeta_S\le c(E)$ for every component.

\paragraph{Pseudoultrametrics and balls.}
A pseudoultrametric on $R$ is a symmetric $p\colon R\times R\to[0,\infty)$ with $p_{ii}=0$ and $p_{ik}\le\max(p_{ij},p_{jk})$. For a height $a>0$, the relation $p_{ij}<a$ is an equivalence relation; its classes are the \emph{$p$-balls at height $a$}. Let $V_p(E)$ be the cost of a minimum spanning tree of a nonempty $E\subseteq R$ under $p$, and let $N_p(E,a)$ be the number of $p$-balls at height $a$ that meet $E$. Then
\begin{equation}\label{eq:ballint}
V_p(E)=\int_0^\infty\bigl(N_p(E,a)-1\bigr)\,da .
\end{equation}
Indeed, the $p$-balls restricted to $E$ are the components formed by Kruskal's algorithm after all pairs of weight less than $a$ have been considered, so the integrand counts the tree edges of weight at least $a$. The same identity holds for any tree on $R$ with edge weights $\pi_e$ when $p_{ij}$ is the largest weight on the tree path from $i$ to $j$: the balls at height $a$ are the components left after deleting the edges of weight at least $a$, so $V_p(R)=\sum_e\pi_e$.

The \emph{bottleneck distance} $\Dst(i,j)$ is the minimum, over all sequences $i=i_0,i_1,\dots,i_k=j$ in $R$, of $\max_l\dist(i_{l-1},i_l)$. It is an ultrametric (a pseudoultrametric before zero-length edges are contracted), $\Dst\le\dist$, and $V_{\Dst}(R)=\MST$, because the components of Kruskal's algorithm on $(R,\dist)$ at threshold $a$ are exactly the classes of $\Dst<a$. More generally, contracting a nonempty $E\subseteq R$ to a single vertex lowers the MST cost by exactly $V_{\Dst}(E)$: at each height the contraction fuses the $N_{\Dst}(E,a)$ classes that meet $E$ into one.

\paragraph{Reductions.}
For the proof of Theorem~\ref{thm:upper} we contract all edges of length zero. This changes none of $B$, $\Hinf$, $c(E)$, $\dist$. If $\dist(i,j)=0$ for terminals $i,j$, the hypothesis gives $p_{ij}=V_p(\{i,j\})\le c(\{i,j\})=0$, so $p$ and $Q$ descend to the quotient and all quantities $V_p$, $V_Q$ are unchanged. From now until the end of Section~\ref{sec:cert} all edge lengths are positive. If only one terminal remains, or more generally if $Q$ vanishes identically, then $V_Q(R)=0$ and there is nothing to prove. We assume $\amax:=\max_{i,j}Q_{ij}>0$. The pointwise maximum of two pseudoultrametrics is a pseudoultrametric.

\section{Connector masses and cut packing}\label{sec:mass}

Throughout Sections~\ref{sec:mass}--\ref{sec:cert}, $p$ satisfies $c(E)\ge V_p(E)$ for all nonempty $E\subseteq R$ and $Q=\max(p,\Dst/2)$.

\subsection{Masses}

Let $\delta(\xi)=\min_{i\in R}\dist(\xi,i)$. Fix a point $\xi$ and a height $a>\delta(\xi)$, and let $i_0$ be a terminal nearest to $\xi$. Define the \emph{active class}
\[
D=D(\xi,a)=\{j\in R:\ \Dst(i_0,j)<2a\}.
\]
Every terminal $j$ with $\dist(\xi,j)<a$ lies in $D$, since $\Dst(i_0,j)\le\dist(i_0,j)<2a$. In particular $D$ does not depend on the choice of $i_0$ when several terminals are nearest. For $i,j\in D$ we have $\Dst(i,j)/2<a$, so $Q_{ij}<a$ if and only if $p_{ij}<a$. Hence the $Q$-balls at height $a$ that meet $D$ are exactly the nonempty intersections of $D$ with $p$-balls at height $a$, and each of them is contained in $D$.

\begin{definition}\label{def:mass}
For every $Q$-ball $C$ at height $a$ contained in the active class $D(\xi,a)$, put
\[
u_C(\xi)=\min_{\varnothing\ne E\subseteq C}\bigl\{c_\xi(E)-V_p(E)\bigr\},\qquad x_C(\xi,a)=\pos{1-\frac{u_C(\xi)}{a}} .
\]
All $Q$-balls outside $D$ have mass zero. We call $u_C$ the \emph{connector excess} and $x_C$ the \emph{mass} of $C$.
\end{definition}

The definition involves every $Q$-ball inside $D$, including balls all of whose terminals are at distance $a$ or more from $\xi$. Such a ball can have positive mass, because a connector to several of its terminals may cost less than $V_p(E)+a$.

\begin{example}[Mass without a nearby terminal]\label{ex:far}
Let $R=\{0,1,2\}$ with edges $0$--$3$ and $1$--$3$ of length $2$, $3$--$4$ of length $6$, $4$--$2$ of length $7$, and $0$--$2$ of length $12$. The instance is MST-optimal with $\OPT=16$; take $p=\Dst$. At $\xi=4$ and $a=15/2$ the ball $\{0,1\}$ has both terminals at distance $8>a$, yet $u_{\{0,1\}}=10-4=6$ and $x_{\{0,1\}}=1/5$. The singleton $\{2\}$ has mass $1/15$.
\end{example}

\begin{example}[A jump at the cutoff]\label{ex:jump}
Let $R=\{0,1,2\}$ with edges $0$--$3$ and $1$--$3$ of length $1$, $3$--$4$ of length $2$, and $0$--$2$ of length $10$, and $p=\Dst$. At $\xi=4$ we have $\delta(\xi)=3$ and $u_{\{0,1\}}=4-2=2$. Masses are defined only for $a>\delta(\xi)$, so the mass of $\{0,1\}$ enters at the cutoff $a=\delta(\xi)$ with the positive value $1/3$. Jumps of this kind are paid for by the boundary term $-\ell'\,G$ in Section~\ref{sec:int}.
\end{example}

\begin{example}[Three equal masses]
Three terminals pairwise joined by edges of length $1$, with a center joined to each by an edge of length $2/3$ and $p=\Dst$: at the center, as $a\uparrow1$, each mass tends to $1/3$.
\end{example}

For a fixed set $C$, the function $u_C$ is nonnegative, because $c_\xi(E)\ge c(E)\ge V_p(E)$, and $1$-Lipschitz in $\xi$, because a shortest path between two points can be appended to any connector.

\begin{lemma}[Total mass]\label{lem:sum}
Let $a>\delta(\xi)$. Then $1-\delta(\xi)/a\le\sum_C x_C(\xi,a)\le1$. More precisely, if $C_1,\dots,C_m$ are distinct $Q$-balls inside $D(\xi,a)$ and $\varnothing\ne E_k\subseteq C_k$, then with $E=\bigcup_k E_k$,
\begin{equation}\label{eq:union}
V_p(E)\ \ge\ \sum_{k=1}^m V_p(E_k)+(m-1)a .
\end{equation}
\end{lemma}

\begin{proof}
The lower bound on the sum follows by taking $E=\{i_0\}$ in the ball of a nearest terminal. For \eqref{eq:union}, the sets $E_k$ lie in distinct $p$-balls at height $a$. At every height $a'\le a$ they therefore meet pairwise disjoint collections of $p$-balls, so $N_p(E,a')-1=\sum_k(N_p(E_k,a')-1)+(m-1)$. At heights $a'>a$ each $E_k$ meets one $p$-ball and $N_p(E,a')-1\ge0$. Integrating with \eqref{eq:ballint} gives \eqref{eq:union}.

Now let $C_1,\dots,C_m$ be the balls of positive mass, $m\ge1$, with minimizing sets $E_k$. The union of minimizing connectors is connected through $\xi$, so
\[
\sum_k u_{C_k}=\sum_k c_\xi(E_k)-\sum_k V_p(E_k)\ \ge\ c(E)-V_p(E)+(m-1)a\ \ge\ (m-1)a .
\]
Hence $\sum_k x_{C_k}=m-\sum_k u_{C_k}/a\le1$.
\end{proof}

Call $a>0$ a \emph{hierarchy height} if it equals $Q_{ij}$ or $\Dst(i,j)/2$ for some $i,j$. Between consecutive hierarchy heights, and while $a>\delta(\xi)$, the active class and its balls do not change.

\begin{lemma}[Evolution of masses]\label{lem:evolve}
Fix $\xi$.
\begin{enumerate}
\item[(a)] On an open interval of heights above $\delta(\xi)$ that contains no hierarchy height, every mass is continuous and nondecreasing in $a$. Wherever $x_C>0$ on that interval, $a\,\partial_a x_C=1-x_C$. At a fixed height, as $\xi$ moves along an edge at unit speed inside a region where $D(\xi,a)$ is constant, $x_C$ is Lipschitz and $|a\,\partial_\xi x_C|\le1$ almost everywhere.
\item[(b)] Let $a>\delta(\xi)$ be a hierarchy height and let $C$ be a $Q$-ball inside the active class just above $a$. If $C_1,\dots,C_m$ are the $Q$-balls contained in $C$ that have positive mass just below $a$, then $x_C(\xi,a^+)\ge\sum_k x_{C_k}(\xi,a^-)$. Every ball with positive mass just below $a$ is contained in such a $C$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is immediate from $x_C=(1-u_C/a)^+$, since $u_C$ does not depend on $a$ and is $1$-Lipschitz in $\xi$. For (b), the active class is nondecreasing in $a$ and $Q$-balls merge as $a$ grows, which gives the last claim; this covers simultaneous mergers of $p$-balls and enlargements of the active class. If $m=0$ there is nothing to prove. Otherwise let $E_k\subseteq C_k$ attain $u_{C_k}(\xi)$. At all heights $a'<a$ close to $a$ the children lie in one active class and in distinct $Q$-balls, hence in distinct $p$-balls. The proof of \eqref{eq:union} therefore applies verbatim with this value of $a$: below $a$ the sets $E_k$ meet disjoint collections of $p$-balls, and above $a$ each meets exactly one. Using $E=\bigcup_kE_k\subseteq C$ as a candidate in the definition of $u_C$,
\[
u_C\ \le\ \sum_k c_\xi(E_k)-V_p(E)\ \le\ \sum_k u_{C_k}-(m-1)a,
\qquad\text{so}\qquad
1-\frac{u_C}{a}\ \ge\ \sum_k\Bigl(1-\frac{u_{C_k}}{a}\Bigr). \qedhere
\]
\end{proof}

At a terminal $\xi=i$ we have $\delta(\xi)=0$, and Lemma~\ref{lem:sum} shows that the ball containing $i$ has mass one and all others have mass zero, at every height.

\subsection{From prices to cuts}

A \emph{branch} of the $Q$-hierarchy is a $Q$-ball $C\subsetneq R$ together with the maximal interval $(a_C^-,a_C^+]$ of heights at which $C$ is a $Q$-ball. Here $a_C^-=\max_{i,j\in C}Q_{ij}$ and $a_C^+=\min_{i\in C,\,j\notin C}Q_{ij}$; we keep only branches of positive length $\len(C)=a_C^+-a_C^-$ and identify a branch with its set $C$. Let $\mathcal{H}$ be the finite set of branches. By \eqref{eq:ballint}, $\sum\{\len(C):C\in\mathcal{H},\ o\notin C\}=V_Q(R)$, since at each height exactly one ball contains $o$.

For a vector $v\in\RR^{\mathcal{H}}$ define the norm
\[
N(v)=\max_{J\subseteq\mathcal{H}}\Bigl|\sum_{j\in J}v_j\Bigr|=\max\Bigl\{\sum_j v_j^+,\ \sum_j v_j^-\Bigr\}.
\]

\begin{lemma}[Cut packing]\label{lem:pack}
Let $g,w>0$ and $\varepsilon\ge0$, and write $\len_\varepsilon(C)=(a_C^+-\max(a_C^-,\varepsilon))^+$. Suppose $\Pi\colon\cV\to\RR^{\mathcal{H}}$ satisfies
\begin{enumerate}
\item[(a)] for every terminal $i$ and branch $C$, $\Pi_C(i)=g\len_\varepsilon(C)$ if $i\in C$ and $\Pi_C(i)=0$ otherwise;
\item[(b)] $N(\Pi(u)-\Pi(v))\le w\len(uv)$ for every edge $uv$.
\end{enumerate}
Then $\frac gw\int_\varepsilon^\infty(N_Q(R,a)-1)\,da\le B$.
\end{lemma}

\begin{proof}
Discard all coordinates of branches containing $o$. For every other branch clip $\Pi_C$ to the interval $[0,g\len_\varepsilon(C)]$ and divide by $w$; call the result $\pi_C$. Discarding and clipping do not increase any positive or negative part of a difference, so $\sum_C(\pi_C(u)-\pi_C(v))^+\le\len(uv)$ for every arc $(u,v)$. For each remaining branch $C$ let $0=\tau_0<\tau_1<\dots<\tau_k$ be the distinct values of $\pi_C$ on $\cV$ together with $0$, and give each set $S_l=\{v:\pi_C(v)\ge\tau_l\}$ the weight $\tau_l-\tau_{l-1}$. Each $S_l$ contains $C$ and excludes $o$, because $\pi_C$ attains its maximum $(g/w)\len_\varepsilon(C)$ on $C$ and vanishes at $o$. The weights of those $S_l$ with $u\in S_l$ and $v\notin S_l$ sum to $(\pi_C(u)-\pi_C(v))^+$. Adding weights over all branches gives a feasible dual solution of BCR of value $(g/w)\sum_{o\notin C}\len_\varepsilon(C)$, which is the claimed integral.
\end{proof}

With $\varepsilon=0$ the lemma yields $V_Q(R)\le(w/g)B$. The rest of the upper-bound proof constructs such a price map $\Pi$ for every $\varepsilon>0$ with $w/g=K$.

\section{Cross-height pricing with symmetric decay}\label{sec:price}

\subsection{Pricing data and the differential tests}

For $n\ge1$ let $\Delta_n=\{y\in\RR^n: y_i\ge0,\ t:=\sum_i y_i\le1\}$. Coordinates are called \emph{slots}. For a vector-valued $F$ and $J\subseteq[n]=\{1,\dots,n\}$ we write $F_J=\sum_{i\in J}F_i$, and $\partial_j$ is the partial derivative in slot $j$, taken one-sided on the boundary. Define
\[
\cD F(y)=\sum_{j=1}^n(1-y_j)\,\partial_jF(y).
\]
By Lemma~\ref{lem:evolve}(a), if $y$ is the vector of positive masses then $\cD F=a\,\partial_aF(y)$.

\begin{definition}[Pricing data]\label{def:data}
\emph{Pricing data} consist of constants $\beta\in(0,1)$ and, for every $n\ge1$, nonnegative functions $G=(G_1,\dots,G_n)$, $W$, $M$, and $h_0$ on $\Delta_n$ with the following properties.
\begin{enumerate}
\item[(P1)] \emph{Consistency.} $W$, $M$, $h_0$ are invariant and $G$ is equivariant under permutations of the slots. Appending a zero slot leaves $W$, $M$, $h_0$ and the old coordinates of $G$ unchanged and gives value zero to the new coordinate. All four functions vanish at the origin.
\item[(P2)] \emph{Regularity.} $G$, $W$, $M$ are continuous on $\Delta_n$, and all four functions extend to $C^\infty$ functions on a neighborhood of $\Delta_n\setminus\{0\}$ inside $\{t>0\}$. In each fixed dimension, $W,G=O(t^\beta)$, $\nabla W,\nabla G=O(t^{\beta-1})$, $M=O(t^{1+\beta})$, $\nabla M=O(t^\beta)$, $h_0=O(t)$, and $\nabla h_0=O(1)$. Moreover $h_0(y)=t^{1-d}\,\mathcal{P}(y)$ for some integer $d\ge1$ and polynomial $\mathcal{P}$.
\item[(P3)] \emph{Endpoints.} $W_*=W(e_1)>0$ and $G(e_1)=G_*e_1$ with $G_*>0$. On the axis $n=1$, $h_0(1)=h_0'(1)=0$.
\item[(P4)] \emph{Monotonicity.} $W$ and $M$ do not decrease when a coordinate is increased or when two coordinates are replaced by their sum. $M$ depends only on $t$.
\item[(P5)] \emph{Domination.} $\sum_iG_i\le W$.
\end{enumerate}
\end{definition}

Fix $\rho=10^{-14}$ and $\gamma=1-\rho$. For a rate function $h$ in place of $h_0$, consider the \emph{envelope test}
\begin{equation}\label{eq:env}
\sum_{i=1}^nG_i(y)\ <\ \cD M(y)+(1+h(y))\,M(y)
\end{equation}
and the \emph{gradient test}
\begin{equation}\label{eq:grad}
\sum_{j=1}^n\bigl|\partial_jG_J(y)-b\,\partial_jh(y)\bigr|\ \le\ \gamma\bigl(\cD W(y)+h(y)W(y)\bigr).
\end{equation}
Both tests are required for \emph{every} dimension $n\ge1$ and \emph{every} $y\in\Delta_n$ with $t>0$, where any number of the $n$ slots may be zero. The gradient test is required, in addition, for \emph{every} subset $J\subseteq[n]$ and both $b\in\{0,M(y)\}$. Since the left side of \eqref{eq:grad} is convex in $b$, it then holds for all $b\in[0,M(y)]$.

Section~\ref{sec:cert} constructs pricing data with $W_*/G_*=K$ and proves the following.

\begin{proposition}[Certified tests]\label{prop:tests}
There are pricing data with $\beta=13/20$ and $W_*/G_*=K$ such that, with $h=h_0$:
\begin{enumerate}
\item[(T1)] The envelope test \eqref{eq:env} holds for all $n\ge1$ and all $y\in\Delta_n$ with $t>0$.
\item[(T2)] The gradient test \eqref{eq:grad} holds for all $n\ge1$, all $y\in\Delta_n$ with $t>0$, all $J\subseteq[n]$, and all $b\in\{0,M(y)\}$. The inequality is strict unless $n=1$ and $t=1$, in which case both sides are zero.
\item[(T3)] Property (T2), including strictness, persists if for each slot $j$ with $y_j=0$ the term $\partial_jh_0(y)$ is multiplied by an arbitrary factor $\vartheta_j\in[0,1]$, chosen independently for each such slot.
\item[(T4)] For each fixed $n$ there are $\eta_n>0$ and $t_n>0$ such that for $0<t<t_n$ the difference between the right and left sides is at least $\eta_n t^{\beta-1}$ in \eqref{eq:grad}, for all $J$ and $b$, and at least $\eta_n t^{\beta}$ in \eqref{eq:env}.
\item[(T5)] For $n=1$ there is $\eta'>0$ such that the difference in \eqref{eq:grad} is at least $\eta'(1-t)$ for $1/2\le t\le1$.
\end{enumerate}
\end{proposition}

The purpose of (T3) is to permit the modification of the next subsection. The tables allow $\partial_jh_0\ne0$ on a zero slot; (T3) guarantees that damping these derivatives arbitrarily is harmless.

\subsection{A smooth rate with vanishing derivative on unused slots}\label{sec:smooth}

We now convert $h_0$ into a rate that is smooth on all of $\Delta_n$, has derivative exactly zero in every slot of zero mass, and obeys the same tests. One conversion serves all instances.

\paragraph{Thresholding.}
Replace each mass $x_i$ of Definition~\ref{def:mass} by
\[
y_i=\phi(x_i)=\frac{(x_i-\rho)^+}{\gamma}.
\]
The map $\phi$ is nondecreasing, maps $[0,1]$ onto $[0,1]$, fixes $0$ and $1$, and satisfies $\phi(x)\le x$. It is superadditive: $\phi(x+x')\ge\phi(x)+\phi(x')$, since for $x,x'>\rho$ the two sides differ by $\rho/\gamma$ and otherwise monotonicity applies. Consequently $y=\phi(x)$ (applied coordinatewise) lies in the simplex, unit vectors are preserved, and Lemma~\ref{lem:evolve}(b) carries over to $y$. Each slot with $y_i>0$ has $x_i>\rho$, so fewer than $10^{14}$ slots are positive, for every instance. On a slot with $y_i>0$,
\[
a\,\partial_ay_i=\frac{1-x_i}{\gamma}=1-y_i,\qquad |a\,\partial_\xi y_i|\le\frac1\gamma .
\]

\paragraph{Smoothing.}
For $\lambda>0$ and $v>0$ put
\[
E_\lambda(v)=\exp\Bigl(-\frac{\lambda(1-v)}{v}\Bigr),\qquad f_\lambda(v)=v\,E_\lambda(v),
\]
and extend both by zero to $v\le0$. For $y\in\Delta_n$ define
\[
z_i=f_\lambda(y_i),\qquad \tau=\sum_iz_i,\qquad h_\lambda(y)=E_\lambda(\tau)\,h_0(z),
\]
with $h_\lambda=0$ when $\tau=0$. The rate used in the construction is $h_\lambda(\phi(x))$.

\begin{lemma}\label{lem:flat}
Let $0<\lambda\le1$.
\begin{enumerate}
\item[(a)] $0\le v-f_\lambda(v)\le\lambda$ for $v\in[0,1]$.
\item[(b)] $0\le f_\lambda'(v)=E_\lambda(v)(1+\lambda/v)\le e^\lambda$ for $v>0$, and $f_\lambda'(v)\to1$ as $\lambda\to0$, uniformly for $v$ in compact subsets of $(0,1]$.
\item[(c)] $(\lambda/\tau)E_\lambda(\tau)\le e^{\lambda-1}$ for $\tau>0$.
\item[(d)] $h_\lambda$ is the restriction of a nonnegative $C^\infty$ function on $\RR^n$, and so is $x\mapsto h_\lambda(\phi(x))$. If $y_j=0$ then $\partial_jh_\lambda(y)=0$. Moreover $h_\lambda(e_1)=0$ and $\nabla h_\lambda(e_1)=0$.
\item[(e)] In each fixed dimension there is a constant $C_n$, independent of $\lambda\in(0,1]$, with $h_\lambda\le C_nt$ and $|\partial_jh_\lambda|\le C_n$ on $\Delta_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $v-f_\lambda(v)=v(1-E_\lambda(v))\le v\cdot\lambda(1-v)/v=\lambda(1-v)$. (b) With $\sigma=\lambda/v$ we have $f_\lambda'(v)=e^\lambda e^{-\sigma}(1+\sigma)\le e^\lambda$. (c) Similarly $\sigma e^{\lambda-\sigma}\le e^{\lambda-1}$.

(d) Every derivative of $E_\lambda(v)v^{-k}$, for fixed $k$, is a polynomial in $1/v$ times $E_\lambda(v)$ and tends to $0$ as $v\downarrow0$. Hence $E_\lambda(v)v^{-k}$ and $f_\lambda$ are flat and $C^\infty$ on $\RR$. By (P2), $E_\lambda(\tau)h_0(z)$ is a polynomial in $z$ times the smooth function $E_\lambda(\tau)\tau^{1-d}$ of $\tau=\sum_iz_i$, so it is $C^\infty$ in $z\in\RR^n$ and vanishes for $\tau\le0$. The composition $x_i\mapsto f_\lambda((x_i-\rho)/\gamma)$ agrees with $f_\lambda(\phi(x_i))$ and is $C^\infty$. For $\tau>0$ the chain rule gives
\begin{equation}\label{eq:chain}
\partial_jh_\lambda(y)=f_\lambda'(y_j)\Bigl[\frac{\lambda}{\tau^2}E_\lambda(\tau)\,h_0(z)+E_\lambda(\tau)\,\partial_jh_0(z)\Bigr],
\end{equation}
which vanishes when $y_j=0$ because $f_\lambda'(0)=0$. At $y=e_1$ we have $z=e_1$, $\tau=1$, and $h_0(e_1)=0$. By (P1), $\partial_1h_0(e_1)$ equals the axis derivative $h_0'(1)=0$, and all other partial derivatives of $h_\lambda$ carry the factor $f_\lambda'(0)=0$.

(e) By (P2), $h_0(z)\le C\tau$ and $|\partial_jh_0(z)|\le C$. Thus $h_\lambda\le C\tau\le Ct$, and by \eqref{eq:chain}, (b), and (c), $|\partial_jh_\lambda|\le e^\lambda(Ce^{\lambda-1}+C)$.
\end{proof}

\begin{lemma}[Persistence under smoothing]\label{lem:compact}
Assume (T1)--(T5). There is $\lambda_0\in(0,1]$ such that for every $\lambda\in(0,\lambda_0)$, every dimension $1\le n\le10^{14}$, every $y\in\Delta_n$ with $t>0$, every $J\subseteq[n]$, and every $b\in\{0,M(y)\}$, the tests \eqref{eq:env} and \eqref{eq:grad} hold with $h=h_\lambda$.
\end{lemma}

\begin{proof}
Suppose not. Then there are $\lambda_k\downarrow0$ and, for each $k$, a dimension, a point $y^{(k)}$ with positive total mass, and a violated test. There are finitely many dimensions, subsets $J$, and choices of the endpoint $b\in\{0,M\}$, and $\Delta_n$ is compact. Passing to a subsequence, we may assume that $n$ and the violated test (including $J$ and the choice of endpoint) are fixed and that $y^{(k)}\to y^*\in\Delta_n$. Write $t^*=\sum_iy_i^*$, and let $\Delta_{\mathrm{env}}(h;y)$ and $\Delta_{\mathrm{gr}}(h;y)$ denote the right side minus the left side of \eqref{eq:env} and \eqref{eq:grad}. At each $k$ the relevant margin for $h_{\lambda_k}$ is $\le0$ (envelope) or $<0$ (gradient). Only the terms containing $h$ or $\nabla h$ depend on $\lambda$.

\smallskip
\noindent\emph{Case 1: $t^*>0$, and either the envelope test is violated or $(n,t^*)\ne(1,1)$.}
By Lemma~\ref{lem:flat}(a), $z^{(k)}\to y^*$ and $\tau_k\to t^*>0$. As $h_0$ is $C^\infty$ near $y^*$, we get $h_{\lambda_k}(y^{(k)})\to h_0(y^*)$, so a violated envelope test would give $\Delta_{\mathrm{env}}(h_0;y^*)\le0$, contradicting (T1). For the gradient test, the bracket in \eqref{eq:chain} tends to $\partial_jh_0(y^*)$. If $y_j^*>0$ then $f'_{\lambda_k}(y_j^{(k)})\to1$. If $y_j^*=0$, Lemma~\ref{lem:flat}(b) lets us pass to a further subsequence along which $f'_{\lambda_k}(y_j^{(k)})$ converges to some $\vartheta_j\in[0,1]$. Hence $\Delta_{\mathrm{gr}}(h_{\lambda_k};y^{(k)})$ converges to the margin of \eqref{eq:grad} at $y^*$ in which $\partial_jh_0$ is multiplied by $\vartheta_j$ on the zero slots. This limit is positive by (T2) and (T3), a contradiction. Note that this case includes $y^*=e_1$ whenever $n\ge2$.

\smallskip
\noindent\emph{Case 2: the gradient test is violated and $(n,t^*)=(1,1)$.}
Here $y=t$ is a scalar. On the interval $[1/2,1]$, $f_\lambda\to\mathrm{id}$ and $E_\lambda\to1$ in the $C^2$ topology as $\lambda\to0$ (for small $\lambda$, $f_\lambda([1/2,1])\subseteq[1/4,1]$, where $h_0$ is $C^\infty$). Therefore $\psi_\lambda=h_\lambda-h_0$ satisfies $\|\psi_\lambda''\|_{\infty,[1/2,1]}\to0$. By (P3) and Lemma~\ref{lem:flat}(d), $\psi_\lambda(1)=\psi_\lambda'(1)=0$, so
\[
|\psi_\lambda'(t)|\le(1-t)\,\|\psi_\lambda''\|_\infty,\qquad |\psi_\lambda(t)|\le(1-t)^2\,\|\psi_\lambda''\|_\infty .
\]
The change in the margin is bounded by
\[
\bigl|\Delta_{\mathrm{gr}}(h_\lambda;t)-\Delta_{\mathrm{gr}}(h_0;t)\bigr|\le\gamma W|\psi_\lambda|+M|\psi_\lambda'|=o(1)\,(1-t)\qquad(\lambda\to0).
\]
By (T5) the margin for $h_\lambda$ is at least $\frac12\eta'(1-t)\ge0$ near $t=1$ for small $\lambda$, so the test is not violated.

\smallskip
\noindent\emph{Case 3: $t^*=0$.}
By Lemma~\ref{lem:flat}(e) and (P2), replacing $h_0$ by $h_\lambda$ changes $\Delta_{\mathrm{gr}}$ by at most $\gamma W|h_\lambda-h_0|+M\sum_j|\partial_jh_\lambda-\partial_jh_0|=O(t^{1+\beta})$ and changes $\Delta_{\mathrm{env}}$ by $O(t^{2+\beta})$, with constants depending only on $n$. After multiplying by $t^{1-\beta}$ and $t^{-\beta}$ respectively, both perturbations are $O(t^2)$, whereas by (T4) the rescaled margins for $h_0$ are at least $\eta_n$ near the origin. This is again a contradiction.
\end{proof}

From now on $\lambda\in(0,\lambda_0)$ is fixed. The choice depends only on the pricing data and not on the instance.

\begin{remark}[Direct integration]\label{rem:direct}
The threshold and the smoothing are conveniences that provide a dimension bound independent of the instance and a globally smooth rate. For any fixed instance the number of slots is finite anyway, and the argument of Sections~\ref{sec:int} and~\ref{sec:reg} applies verbatim with $y_i=x_i$, with $h_0$ in place of $h_\lambda$, and with the factor $1$ in place of $\gamma$ in \eqref{eq:grad}. That variant uses only (T1), (T2), and the bounds in (P2), involves no uncomputed parameter, and gives the same constant $K$. Either way, Theorem~\ref{thm:upper} asserts the existence of a dual solution of BCR.
\end{remark}

\subsection{Integration across heights}\label{sec:int}

Fix $\varepsilon\in(0,\amax)$. For a point $\xi$ let $\ell(\xi)=\max(\delta(\xi),\varepsilon)$. For $a\in(\ell(\xi),\amax]$ let $y(\xi,a)$ be the vector of thresholded masses $y_C=\phi(x_C(\xi,a))$. The \emph{active slots} at $(\xi,a)$ are precisely the branches $C$ with $y_C(\xi,a)>0$; let $n=n(\xi,a)$ be their number and identify $y(\xi,a)$ with a point of $\Delta_n$. We evaluate $G$, $W$, $M$, $h_\lambda$ on this point, and set them to zero when $n=0$. By (P1) the values do not change if further zero slots are appended. Whenever \eqref{eq:env} or \eqref{eq:grad} is invoked below, the dimension is this number $n$ of active slots, so that $\cD$ differentiates exactly in the slots that move with the height.

The running price $P(\xi,a)\in\RR^{\mathcal{H}}$ is defined by $P(\xi,\ell(\xi))=0$ and
\begin{equation}\label{eq:ode}
\frac{dP}{da}=G\bigl(y(\xi,a)\bigr)-\frac{h_\lambda\bigl(y(\xi,a)\bigr)}{a}\,P,\qquad \ell(\xi)<a<\amax,
\end{equation}
where $G_C$ is fed into the coordinate of branch $C$ and all inactive coordinates receive zero. Explicitly, with
\[
\Psi(\xi;v,a)=\exp\Bigl(-\int_v^a h_\lambda(y(\xi,s))\,\frac{ds}{s}\Bigr)\in(0,1],
\]
we have
\begin{equation}\label{eq:duhamel}
P(\xi,a)=\int_{\ell(\xi)}^a G\bigl(y(\xi,v)\bigr)\,\Psi(\xi;v,a)\,dv .
\end{equation}
Thus $P\ge0$ and $P$ is continuous in $a$, also across hierarchy heights. The final price is $\Pi(\xi)=P(\xi,\amax)$, and $\Pi(\xi)=0$ if $\ell(\xi)\ge\amax$.

Along the path $a\mapsto y(\xi,a)$ at fixed $\xi$, between consecutive breakpoints (hierarchy heights and heights at which a slot becomes active) the set of active slots is constant and $a\,\partial_aF(y)=\cD F(y)$ for $F\in\{W,M\}$. At a breakpoint $W(y)$ and $M(y)$ do not jump downward: an activation is continuous, and at a hierarchy height the new vector arises from the old one by merging groups of coordinates, increasing coordinates, and adding coordinates, so (P4) applies. The same reasoning gives $W\le W_*$ everywhere. Absolute continuity of $W(y)$ and $M(y)$ between breakpoints follows from the integrability estimate in Section~\ref{sec:reg}.

\begin{lemma}[Terminal prices]\label{lem:term}
For each terminal $i$, $\Pi_C(i)=G_*\len_\varepsilon(C)$ if $i\in C$ and $\Pi_C(i)=0$ otherwise.
\end{lemma}

\begin{proof}
At $\xi=i$, $\ell=\varepsilon$ and $y$ is the unit vector of the unique branch containing $i$ at each height. There $G=G_*e_C$ and $h_\lambda=0$, so \eqref{eq:duhamel} integrates the constant $G_*$ over $(\max(a_C^-,\varepsilon),a_C^+]$.
\end{proof}

\begin{lemma}[Comparison]\label{lem:compare}
Let $[a_0,a_1]\subseteq(0,\infty)$. Let $Z$ be absolutely continuous on $[a_0,a_1]$, and let $\mathcal{W}$ be defined on $[a_0,a_1]$ minus finitely many breakpoints, absolutely continuous on the closure of each intervening subinterval, with $\mathcal{W}(a^+)\ge\mathcal{W}(a^-)$ at each breakpoint. Let $\kappa\ge0$ be bounded and $\Phi$ integrable, and suppose that almost everywhere $aZ'+\kappa Z=\Phi$ and $|\Phi|\le a\mathcal{W}'+\kappa\mathcal{W}$. If $|Z(a_0)|\le\mathcal{W}(a_0^+)$, then $|Z(a)|\le\mathcal{W}(a)$ wherever $\mathcal{W}$ is defined.
\end{lemma}

\begin{proof}
With $I(a)=\exp(\int_{a_0}^a\kappa\,ds/s)$, on each subinterval $(I(\mathcal{W}\mp Z))'=(I/a)\bigl(a\mathcal{W}'+\kappa\mathcal{W}\mp\Phi\bigr)\ge0$, and at breakpoints $I(\mathcal{W}\mp Z)$ does not decrease.
\end{proof}

\begin{lemma}[Envelope]\label{lem:envelope}
$\sum_CP_C(\xi,a)\le a\,M(y(\xi,a))$ for all $a\in[\ell(\xi),\amax]$.
\end{lemma}

\begin{proof}
Let $Z=a^{-1}\sum_CP_C$. Summing \eqref{eq:ode} over coordinates gives $a\,\partial_aZ+(1+h_\lambda)Z=\sum_iG_i$. Where $n\ge1$, \eqref{eq:env} gives $\sum_iG_i\le a\,\partial_aM+(1+h_\lambda)M$. Where $n=0$ both $\sum_iG_i$ and $M$ vanish. Apply Lemma~\ref{lem:compare} with $Z(\ell)=0$.
\end{proof}

Now fix a set $\mathcal{J}\subseteq\mathcal{H}$ of branches and put $U(\xi,a)=\sum_{C\in\mathcal{J}}P_C(\xi,a)$. Let $J=J(\xi,a)$ be the set of active slots whose branch lies in $\mathcal{J}$. Consider an edge parametrized by arc length and write $\partial_\xi$ and $\ell'$ for derivatives along it. In Section~\ref{sec:reg} we show that for each fixed $a$ the function $\xi\mapsto U(\xi,a)$ (extended by zero where $a\le\ell(\xi)$) is absolutely continuous, with almost-everywhere derivative $Y=\partial_\xi U$ given for $a>\ell(\xi)$ by
\begin{equation}\label{eq:Y}
Y(\xi,a)=-\ell'(\xi)\,G_J(\xi,\ell^+)\,\Psi(\xi;\ell,a)+\int_{\ell(\xi)}^a\partial_\xi\Bigl[G_J(\xi,v)\,\Psi(\xi;v,a)\Bigr]dv,
\end{equation}
where $G_J(\xi,v)$ abbreviates $G_{J(\xi,v)}(y(\xi,v))$ and $\ell=\ell(\xi)$; for $a\le\ell(\xi)$ one has $Y=0$.

\begin{lemma}[Spatial derivative]\label{lem:spatial}
For almost every $\xi$ on the edge, $|Y(\xi,a)|\le W(y(\xi,a))$ for $\ell(\xi)<a\le\amax$. In particular $|\partial_\xi\sum_{C\in\mathcal{J}}\Pi_C|\le W_*$.
\end{lemma}

\begin{proof}
Differentiating \eqref{eq:Y} in $a$, using $\partial_a\Psi=-(h_\lambda/a)\Psi$ and $\partial_\xi\Psi=-\Psi\int_v^a\partial_\xi h_\lambda\,ds/s$, shows that $Y(\xi,\cdot)$ is absolutely continuous on $[\ell,\amax]$ and
\[
a\,\partial_aY+h_\lambda Y=a\,\partial_\xi G_J-\frac Ua\,a\,\partial_\xi h_\lambda=\sum_{j\,:\,y_j>0}\Bigl(\partial_jG_J-\frac Ua\,\partial_jh_\lambda\Bigr)\,a\,\partial_\xi y_j .
\]
The sum runs precisely over the active slots, that is, the slots with $y_j(\xi,a)>0$. Off the finitely many curves in the $(\xi,a)$-plane on which a slot is activated, every other slot vanishes identically near $(\xi,a)$ and contributes nothing to either spatial derivative. Since $0\le U\le\sum_CP_C$, Lemma~\ref{lem:envelope} gives $b=U/a\in[0,M]$. As $|a\,\partial_\xi y_j|\le1/\gamma$, the gradient test \eqref{eq:grad} in dimension $n(\xi,a)$, extended to all $b\in[0,M]$ by convexity, bounds the right side in absolute value by $\cD W+h_\lambda W=a\,\partial_aW+h_\lambda W$. Where no slot is active the right side and $W$ both vanish.

At the lower endpoint, $Y(\xi,\ell^+)=-\ell'\,G_J(\xi,\ell^+)$. This boundary term accounts for the mass that is present already at the cutoff, whether because $\varepsilon>\delta(\xi)$ or because masses jump in at $a=\delta(\xi)$ as in Example~\ref{ex:jump}. Since $|\ell'|\le1$ and $0\le G_J\le\sum_iG_i\le W$, its absolute value is at most $W(\xi,\ell^+)$. Lemma~\ref{lem:compare} with $\kappa=h_\lambda$ yields $|Y|\le W\le W_*$.
\end{proof}

\subsection{Regularity along edges}\label{sec:reg}

We justify \eqref{eq:Y}. Parametrize one edge by $\xi\in[0,\Lambda]$.

\paragraph{Subdivision.}
For each terminal $i$, $\dist(\xi,i)=\min\{\xi+\dist(0,i),\ \Lambda-\xi+\dist(\Lambda,i)\}$, so $\delta$ is piecewise affine with slopes in $\{-1,1\}$. For each fixed branch $C$ and $E\subseteq C$, a minimum connector through an interior point $\xi$ of the edge leaves $\xi$ through one end or through both, so $c_\xi(E)$ is the minimum of finitely many functions of the form $\mathrm{const}$, $\mathrm{const}+\xi$, $\mathrm{const}-\xi$. Hence every $u_C$ is piecewise affine. Cut $[0,\Lambda]$ at all breakpoints of $\delta$ and of all $u_C$, at all points where a nearest terminal changes, and at all points where $\delta$ crosses $\varepsilon$, $\amax$, or a hierarchy height. On the interior of each resulting piece, one terminal $i_0$ is nearest throughout, $\ell$ is either constant or affine with slope $\pm1$, every $u_C$ is affine, and no hierarchy height lies strictly between two values of $\ell$ on the piece. Consequently, for each $v$, the active class $D(\xi,v)$ and the family of candidate branches are the same for all $\xi$ in the piece with $v>\ell(\xi)$.

\paragraph{Absolute continuity at fixed height.}
Fix a piece and a height $v$, and let $I_v=\{\xi:v>\ell(\xi)\}$, an interval. On $I_v$ each $y_C(\cdot,v)$ is the positive part of an affine function. Splitting $I_v$ where some $y_C$ vanishes, we get finitely many subintervals on each of which the active set is fixed and $t$ is affine in $\xi$. There $|\partial_\xi G_J|\le|\nabla G|\,|\partial_\xi y|\le C'\,t^{\beta-1}$ by (P2), and $t^{\beta-1}$ is integrable in $\xi$ even if the affine function $t$ vanishes at an endpoint. As $G$ is continuous up to $t=0$ and consistent across activations, $\xi\mapsto G_J(\xi,v)$ is absolutely continuous on $I_v$. The same holds for $h_\lambda(y(\xi,s))$, whose spatial derivative is bounded by (P2) and Lemma~\ref{lem:flat}(e), uniformly for $s\ge\varepsilon$. If $\xi\in I_v$ then $\xi\in I_s$ for all $s>v$, so $\Psi(\cdot;v,a)$ is Lipschitz on $I_v$ and may be differentiated under the integral.

\paragraph{Joint integrability.}
We claim $\int\!\!\int|\partial_\xi G_J|\,dv\,d\xi<\infty$ over the piece. Bound $|\partial_\xi G_J|\le C''t^{\beta-1}\one_{t>0}$ and integrate in $v$ first. Fix $\xi$. The total mass $t(v)$ is nondecreasing in $v$. On the finitely many intervals where $0<t<1/2$ we have $dt/d\log v=n-t\ge1/2$, and these intervals project to disjoint ranges of $t$. Hence
\[
\int_{\{v:\,0<t(v)<1/2\}}t^{\beta-1}\,\frac{dv}{v}\ \le\ 2\int_0^{1/2}\theta^{\beta-1}\,d\theta=\frac{2^{1-\beta}}{\beta},
\]
while for $t\ge1/2$ the integrand is bounded. This gives a bound independent of $\xi$.

\paragraph{Differentiation of the integral.}
Write $U(\xi,a)=\int_\varepsilon^a\one_{v>\ell(\xi)}\,F(\xi,v)\,dv$ with $F(\xi,v)=G_J(\xi,v)\Psi(\xi;v,a)$. Take $\xi_1<\xi_2$ in the closed piece. For fixed $v$, the difference of the integrand between $\xi_2$ and $\xi_1$ equals the integral of $\partial_\xi F$ over $[\xi_1,\xi_2]\cap I_v$, plus $F(\xi_v,v)$ if $v=\ell(\xi_v)$ for some $\xi_v\in(\xi_1,\xi_2)$ and $\ell'=-1$, minus $F(\xi_v,v)$ if $\ell'=1$. Here $F(\xi_v,v)$ is the limit from inside $I_v$, which equals $G_J(\xi_v,\ell^+)\Psi(\xi_v;\ell,a)$ because $\ell$ crosses no hierarchy height inside the piece. Substituting $v=\ell(\xi)$ turns the boundary contributions into $\int_{\xi_1}^{\xi_2}-\ell'\,F(\xi,\ell)\,\one_{\ell(\xi)<a}\,d\xi$. Fubini's theorem, licensed by the joint integrability, rearranges the rest. This proves that $U(\cdot,a)$ is absolutely continuous on the closed piece with derivative \eqref{eq:Y}. Applying Fubini once more to $\int_v^a\partial_\xi h_\lambda\,ds/s$ inside $\partial_\xi F$ gives, for almost every $\xi$, the evolution equation used in Lemma~\ref{lem:spatial}. Hierarchy heights do not depend on $\xi$ and produce no boundary terms, so $Y(\xi,\cdot)$ is continuous in $a$ above $\ell$.

\paragraph{Gluing.}
At a subdivision point $\xi_0$ the values of $U$ computed from both sides agree. Indeed, for each fixed $v\ne\ell(\xi_0)$ the integrand converges to its value at $\xi_0$: the excesses $u_C$ are continuous, and if two terminals tie for nearest at $\xi_0$ they determine the same active class for all $v>\delta(\xi_0)$. Dominated convergence applies because $G$ is bounded. Thus $\xi\mapsto\sum_{C\in\mathcal{J}}\Pi_C(\xi)$ is absolutely continuous on the whole edge.

\begin{proof}[Proof of the comparison in Theorem~\ref{thm:upper}, given Proposition~\ref{prop:tests}]
By Lemma~\ref{lem:spatial} and absolute continuity, for every edge $uv$ and every $\mathcal{J}\subseteq\mathcal{H}$ we have $\bigl|\sum_{C\in\mathcal{J}}(\Pi_C(u)-\Pi_C(v))\bigr|\le W_*\len(uv)$, that is, $N(\Pi(u)-\Pi(v))\le W_*\len(uv)$. Lemmas~\ref{lem:term} and~\ref{lem:pack} give $\int_\varepsilon^\infty(N_Q(R,a)-1)\,da\le K B$. Letting $\varepsilon\downarrow0$ proves $V_Q(R)\le KB$. The numerical comparisons are verified in Section~\ref{sec:numbers}.
\end{proof}

\section{The Bernstein certificate}\label{sec:cert}

\subsection{Sampled representations}

Let $r\ge2$ and $\beta\in(0,1)$ be fixed. A \emph{row} is a vector $F=(F_0,\dots,F_r)$ of nonnegative reals, identified with the polynomial $F(t)=\sum_{k=0}^rF_k\binom rk t^k(1-t)^{r-k}$.

For $y\in\Delta_n$ with $t>0$ put $\theta_i=y_i/t$ and draw $d$ slots independently, slot $i$ having probability $\theta_i$. Let $q\in\mathbb{Z}_{\ge0}^n$ be the vector of counts and $\E$ the corresponding expectation. The \emph{shape} of $q$ is the partition of $d$ formed by its positive entries; its \emph{length} $\ell(q)$ is the number of positive entries, called \emph{occupied} slots. A table of degree $d$ assigns to every shape a row $w(q)$, a row $\eta(q)$, and for each occupied slot $i$ a row $g_i(q)$ depending only on the shape and on $q_i$. For unoccupied slots $g_i(q)=0$. Two further rows $w_0$ and $\mu$ do not depend on $q$. Define
\begin{equation}\label{eq:rep}
W=t^\beta\,\E\,w(q)(t),\qquad G_i=t^\beta\,\E\,g_i(q)(t),\qquad h_0=t^{-1}\,\E\,\eta(q)(t),\qquad M=t^{1+\beta}\mu(t),
\end{equation}
extended by zero at $t=0$. We usually suppress the argument $t$. The functions are determined by the positive coordinates of $y$, which gives (P1).

The table is required to satisfy, coefficientwise:
\begin{enumerate}
\item[(C1)] all coefficients are nonnegative, $w(q)\ge w_0$, and $w(q)\ge\sum_ig_i(q)$;
\item[(C2)] $\eta_0(q)=\eta_1(q)=0$ for every $q$, and $\eta_{r-1}=\eta_r=0$ for the shape $(d)$;
\item[(C3)] if $q'$ arises from $q$ by adding two positive counts, then $w(q')\ge w(q)$;
\item[(C4)] $(1+\cR)\mu\ge0$ coefficientwise, with $\cR$ defined below;
\item[(C5)] the last coefficients $W_*=w_r$ and $G_*=g_r$ of the shape $(d)$ are positive.
\end{enumerate}
Condition (C3) is enforced by the verifier through an upward closure: processing shapes from longest to shortest, each coefficient of $w(q')$ is replaced by the maximum of itself and the corresponding coefficients of all $w(q)$ that merge into $q'$. All tests use the closed table.

\subsection{Differentiation of sampled functions}

Let $\cR=\beta+t\,\frac{d}{dt}$ act on rows. For a row-valued function $F$ of $q$ and a slot $j$ put
\[
L_jF(q)=\cR F(q)+\mathcal{S}_jF(q),\qquad \mathcal{S}_jF(q)=\sum_{k}q_k\bigl(F(q-e_k+e_j)-F(q)\bigr).
\]
When $F=g_i$, the identity of the output slot $i$ is kept fixed while draws are moved.

\begin{lemma}\label{lem:deriv}
For $t>0$,
\[
\E\,L_jF=t^{1-\beta}\,\partial_j\bigl(t^\beta\,\E F\bigr),\qquad \sum_jy_j\,\partial_j\bigl(t^\beta\,\E F\bigr)=t^\beta\,\E\,\cR F .
\]
\end{lemma}

\begin{proof}
Since $\partial_j\theta_i=(\one_{i=j}-\theta_i)/t$, differentiating the product measure on ordered samples $(s_1,\dots,s_d)$ gives $\partial_j\E F=t^{-1}\sum_{m=1}^d\bigl(\E F^{(m\to j)}-\E F\bigr)$, where $F^{(m\to j)}$ is $F$ evaluated after the $m$-th draw is reassigned to slot $j$. Grouping draws by their current slot, this is $t^{-1}\E\,\mathcal{S}_jF$. Adding $\partial_j$ acting on $t^\beta$ and on the explicit $t$-dependence of the rows gives the first identity. The second is Euler's formula, as $\E F$ depends on the angular variables only through $\theta$.
\end{proof}

By (C2), $\eta(q)(t)$ is divisible by $t^2$. Writing $\E\,\eta$ as $t^{-d}$ times a polynomial in $y$ shows $h_0=t^{1-d}\mathcal{P}(y)$. Since every angular expectation is bounded and homogeneous of degree zero, Lemma~\ref{lem:deriv} and its analogue for $h_0$ give all bounds in (P2); in particular $h_0=O(t)$ and $\nabla h_0=O(1)$. On the axis only the shape $(d)$ occurs, and (C2) gives $h_0(1)=h_0'(1)=0$.

\subsection{Coefficient tests}

For a count vector $q$ with occupied slots $1,\dots,\ell$, $\ell=\ell(q)$, and one further unoccupied slot $*$, define the polynomials
\begin{align*}
A_{ij}&=L_jg_i(q),\qquad A_{**}=L_*g_*(q),\\
\Gamma_{\mathrm{occ}}&=\sum_{j\le\ell}L_jw(q)-t\,\cR w(q)+\eta(q)\,w_0,\qquad \Gamma_*=L_*w(q),\\
\sigma_j&=\mu\bigl(\eta(q)-t\,\eta(q)'-\mathcal{S}_j\eta(q)\bigr)\qquad(j\le\ell\text{ or }j=*).
\end{align*}
All of them have degree at most $2r$ in $t$, and we express them in the Bernstein basis of degree $2r$. A \emph{coefficient test} compares Bernstein coefficients of the same index $k\in\{0,\dots,2r\}$ in that basis.

\begin{definition}[Coefficient tests at $q$]\label{def:ctests}
For every radial index $k\in\{0,\dots,2r\}$:
\begin{align}
\text{(envelope)}\quad&\textstyle\sum_ig_i<\ell\,(1+\cR)\mu-t\,\cR\mu+\eta\,\mu,\label{eq:cenv}\\
\text{(occupied)}\quad&\textstyle\sum_{j\le\ell}\bigl|\textstyle\sum_{i\in J}A_{ij}+\epsilon\,\sigma_j\bigr|<\gamma\,\Gamma_{\mathrm{occ}},\label{eq:cocc}\\
\text{(fresh)}\quad&\textstyle\bigl|\sum_{i\in J}A_{i*}+\iota+\epsilon\,\sigma_*\bigr|<\gamma\,\Gamma_*,\label{eq:cfresh}
\end{align}
for every subset $J$ of the occupied slots, every $\epsilon\in\{0,1\}$, and every $\iota\in\{0,A_{**}\}$. The only exception is the occupied test for $\ell=1$ at $k=2r$, where $\Gamma_{\mathrm{occ}}$, $A_{11}$, and $\sigma_1$ are required to vanish exactly.
\end{definition}

Occupied slots with equal counts are interchangeable, so it is enough to choose how many slots of each count enter $J$.

\begin{lemma}[From coefficients to functions]\label{lem:c2f}
If a table satisfies (C1)--(C5) and the coefficient tests of Definition~\ref{def:ctests} at every count vector of degree $d$, then \eqref{eq:rep} defines pricing data satisfying (T1)--(T5).
\end{lemma}

\begin{proof}
\emph{Identities.} Fix $n$ and $y\in\Delta_n$ with $t>0$. For a count vector $q$ on $[n]$, regard all $n-\ell(q)$ unoccupied slots as copies of $*$. By Lemma~\ref{lem:deriv} and (C1),
\begin{align*}
t^{1-\beta}(\cD W+h_0W)&=\E\Bigl[\sum_{j=1}^nL_jw-t\,\cR w\Bigr]+\E\eta\cdot\E w\ \ge\ \E\bigl[\Gamma_{\mathrm{occ}}+(n-\ell)\Gamma_*\bigr],\\
t^{1-\beta}\bigl(\partial_jG_J-M\,\partial_jh_0\bigr)&=\E\Bigl[\sum_{i\in J}A_{ij}+\sigma_j\Bigr].
\end{align*}
For the second identity note $\partial_jh_0=t^{-2}\E[-\eta+t\eta'+\mathcal{S}_j\eta]$ and $t^{1-\beta}M=t^2\mu$. For the envelope, $\partial_jM=t^\beta(1+\cR)\mu$ for each $j$, so
\[
t^{-\beta}\bigl(\cD M+(1+h_0)M\bigr)=(n-t)(1+\cR)\mu+t\mu+\E\,\eta\mu=\E\bigl[n(1+\cR)\mu-t\,\cR\mu+\eta\mu\bigr].
\]

\emph{Unoccupied slots.} If $q_i=0$ and $j\ne i$, moving any draw to $j$ leaves slot $i$ empty, so $A_{ij}=0$. Thus in column $j\le\ell$ only occupied members of $J$ matter, and each unoccupied slot $j$ contributes the single term $\bigl|\sum_{i\in J}A_{i*}+\iota+\epsilon\sigma_*\bigr|$ with $\iota=A_{**}$ if $j\in J$ and $\iota=0$ otherwise, matched by its own budget $\gamma\Gamma_*$.

\emph{Averaging.} At each $q$ and $k$, adding \eqref{eq:cocc} and $n-\ell$ copies of \eqref{eq:cfresh} bounds the full sum over $j\in[n]$ by $\gamma(\Gamma_{\mathrm{occ}}+(n-\ell)\Gamma_*)$. The quantities at $y$ are averages of these coefficient inequalities with nonnegative weights (sampling probabilities times Bernstein weights). The triangle inequality moves the average inside the absolute values and proves \eqref{eq:grad}. Likewise \eqref{eq:cenv} and (C4), which lets us pass from $\ell$ to $n\ge\ell$, prove \eqref{eq:env}.

\emph{Strictness.} If $n\ge2$, every $q$ has either $\ell\ge2$, so that \eqref{eq:cocc} is strict at all $k$, or $\ell=1$ and at least one copy of the strict test \eqref{eq:cfresh}. If $n=1$ and $t<1$, some index $k<2r$ has positive weight. This proves (T1) and (T2); at $n=t=1$ only the exceptional coefficient remains.

\emph{(T3).} A slot with $y_j=0$ is unoccupied in every sample. Multiplying $\partial_jh_0$ by $\vartheta_j\in[0,1]$ replaces $\epsilon\sigma_*$ by $\vartheta_j\epsilon\sigma_*$ in each of its copies of \eqref{eq:cfresh}. By convexity in this scalar the strict inequality persists.

\emph{(T4), (T5).} The preceding argument bounds the rescaled margin $t^{1-\beta}\Delta_{\mathrm{gr}}$ from below by an average of coefficient margins, all nonnegative. Let $\eta_0>0$ be the least margin occurring in any coefficient test at index $k=0$. Every sample contributes at least one such margin, with Bernstein weight $(1-t)^{2r}$, so the rescaled margin is at least $\eta_0(1-t)^{2r}$. The same holds for $t^{-\beta}\Delta_{\mathrm{env}}$. For $n=1$, let $\eta_1>0$ be the least margin of the occupied test for the shape $(d)$ over indices $k<2r$. The rescaled margin is then at least $\eta_1\bigl(1-t^{2r}\bigr)\ge\eta_1(1-t)$, and $t^{\beta-1}\ge1$, which gives (T5).

\emph{Remaining properties.} (P5) follows from (C1). $M$ is nondecreasing since $M'(t)=t^\beta(1+\cR)\mu\ge0$. For merge monotonicity of $W$, couple the samples before and after merging two slots by relabeling draws; then counts add and (C3) applies. The fresh test with $J=\varnothing$ and $\epsilon=0$ gives $\Gamma_*\ge0$, hence $\partial_*W\ge0$ for a zero slot. For $0<t<1$ and $0<v\le1-t$, merge monotonicity gives $W(y+ve_i)\ge W(y,v)$, with equality at $v=0$, so $\partial_iW(y)\ge\partial_*W(y)\ge0$. Thus $W$ is nondecreasing in each coordinate on $\{0<t<1\}$, and on $\Delta_n$ by continuity.
\end{proof}

\subsection{Degree elevation}

The cost of checking all partitions grows quickly with $d$. High degrees are reached by elevation combined with local refinement. Given a table of degree $d-1$, the \emph{elevated} table of degree $d$ is
\[
F^{\uparrow}(q)=\frac1d\sum_kq_k\,F(q-e_k),
\]
for $F\in\{w,\eta,g_i\}$, keeping the identity of $i$; if the deleted draw was the only one in slot $i$, then $g_i(q-e_i)=0$. Deleting a uniformly chosen draw from $d$ independent draws leaves $d-1$ independent draws, so $\E_dF^\uparrow=\E_{d-1}F$ and the functions \eqref{eq:rep} are unchanged.

\begin{lemma}[Elevation preserves the tests]\label{lem:elev}
If a table of degree $d-1$ satisfies (C1)--(C5) and all coefficient tests, then so does its elevation to degree $d$.
\end{lemma}

\begin{proof}
(C1), (C2), (C4), (C5) are immediate. For (C3), merging two slots commutes with deleting a draw.

Fix a dimension $n$. Each signed quantity appearing in the tests before absolute values are taken, namely $\sum_{i\in J}A_{ij}+\epsilon\sigma_j$, $\sum_{j\le n}L_jw-t\cR w+\eta w_0$, and $\sum_ig_i$, is, at each radial index, the array of angular Bernstein coefficients of a function on the simplex $\{\theta\ge0:\sum\theta_i=1\}$ that is defined independently of the representation: for instance $t^{1-\beta}\partial_j(t^\beta\E F)$ or $\E\eta\cdot w_0$. These functions are restrictions of homogeneous polynomials of degree $d-1$. Homogeneous polynomials are determined by their restriction to the simplex and have unique Bernstein coefficients in each degree. Therefore the array at degree $d$ is the elevation of the array at degree $d-1$. (For the fixed factor $w_0$ or $\mu$ this is equally true coefficientwise in $k$.)

Now take $q$ of degree $d$ with $\ell$ occupied slots and fix a radial index. For the occupied test use dimension $n=\ell$ and $J\subseteq[\ell]$. By convexity the left side of \eqref{eq:cocc} at $q$ is at most the deletion average of the sums $\sum_{j\le\ell}|\cdots|$ at the predecessors $q-e_a$, and $\Gamma_{\mathrm{occ}}$ is the deletion average of the corresponding budgets in dimension $\ell$. If $q_a\ge2$, the contribution of $q-e_a$ is an occupied test of degree $d-1$. If $q_a=1$, slot $a$ is unoccupied in $q-e_a$ and the contribution is the sum of an occupied test and one fresh test of degree $d-1$; the fresh part makes it strict at every radial index, including $2r$. Consequently every occupied test with $\ell\ge2$ is strict at every index. For $\ell=1$ the only predecessor has shape $(d-1)$, so strictness below index $2r$ and exact vanishing at index $2r$ are inherited.

For the fresh test use dimension $n=\ell+1$. The fresh slot is unoccupied in every predecessor, and its column and budget $\Gamma_*$ at $q$ are averages of those of fresh tests of degree $d-1$. For the envelope test use dimension $n=\ell$; both sides are averages of the corresponding sides at the predecessors, whose own envelope tests were strict in dimension $\ell$ or, after losing a slot, in dimension $\ell-1$ and hence also in dimension $\ell$ by (C4).
\end{proof}

\subsection{Sparse refinement}

The certificate is a sequence of stages $(d_1,k_1),\dots,(d_m,k_m)$ with $d_1<d_2<\cdots$, $k_1=d_1$, and $d_s\ge k_s\ge2$, $k_{s+1}\le k_s$. Stage $1$ specifies the complete table of degree $d_1$. Stage $s\ge2$ elevates the previous table one degree at a time up to $d_s$ and then overwrites all rows of all shapes of length at most $k=k_s$. The overwritten rows are checked against (C1), (C2), (C5), and the closure for (C3) is rerun.

\begin{lemma}[Locality of refinement]\label{lem:local}
Suppose the elevated table satisfies all coefficient tests, and rows are overwritten only for shapes of length at most $k$. After closure, the full table satisfies all coefficient tests provided that
\begin{enumerate}
\item[(i)] all tests hold at all shapes of length at most $k$, and
\item[(ii)] the occupied test \eqref{eq:cocc} holds at every shape of length $k+1$ whose smallest part equals $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Which rows change.} The closure processes shapes by decreasing length and raises $w$ of a shape only in response to shapes exactly one part longer. Shapes of length greater than $k+1$ feed only into shapes of length at least $k+1$, among which (C3) already holds, so nothing of length $\ge k+1$ moves. Shapes of length $k+1$ may raise shapes of length $k$. Hence only rows of length at most $k$ differ from the elevated table, and (C3) holds globally.

\emph{Which tests read a changed row.} A test at $q$ reads rows at $q$ and at $q-e_a+e_j$. Moving one draw changes the length by at most one.
\begin{itemize}
\item If $\ell(q)\ge k+2$, every row read has length at least $k+1$ and is unchanged.
\item If $\ell(q)=k+1$, the envelope test reads only $q$. In the fresh test the target $j=*$ is unoccupied, so $q-e_a+e_*$ has length $k+1$ or $k+2$. In the occupied test the target $j$ is occupied, so $q-e_a+e_j$ has length $k$ if $q_a=1$ and $a\ne j$, and length $k+1$ otherwise. A changed row can therefore be read only by the occupied test and only if $q$ has a part equal to $1$, that is, if its smallest part is $1$.
\item If $\ell(q)\le k$, all tests are rechecked.
\end{itemize}
Every test not covered by (i) or (ii) reads the same rows as before and continues to hold.
\end{proof}

In case (ii) the rows read have length at most $k+1$, and in case (i) at most $k+1$ as well. Since moreover the elevation of a shape of length $\ell$ reads only shapes of length at most $\ell$ and the thresholds $k_s$ are nonincreasing, it suffices to store shapes of length at most $k_s+1$ during stage $s$. The longer shapes exist implicitly and are never needed again. By induction over the stages, Lemmas~\ref{lem:elev} and~\ref{lem:local} show that the final table of degree $d_m$ satisfies all coefficient tests, with no restriction on the dimension $n$.

\subsection{The certified data}\label{sec:numbers}

The file \file{prices.txt} begins with $r=5$, $\beta=13/20$, a denominator $200$ for $w_0$ and $\mu$, and a denominator $2\cdot10^{17}$ for all other rows. The fixed rows are
\[
w_0=\tfrac1{200}(202,202,202,199,198,198),\qquad \mu=\tfrac1{200}(160,146,138,133,130,129).
\]
Each stage lists its shapes in decreasing lexicographic order; for each shape it gives $w$, $\eta$, and one row $g$ for each distinct part size in decreasing order. Table~\ref{tab:stages} records the twelve stages.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrrrrrrrrr@{}}
\toprule
degree $d$ & 12 & 17 & 23 & 29 & 33 & 49 & 67 & 77 & 113 & 172 & 232 & 297\\
\midrule
length $k$ & 12 & 5 & 4 & 4 & 4 & 3 & 3 & 3 & 2 & 2 & 2 & 2\\
shapes & 77 & 119 & 150 & 270 & 378 & 225 & 408 & 533 & 57 & 87 & 117 & 149\\
\bottomrule
\end{tabular}
\caption{The twelve stages of \file{prices.txt}: sampling degree $d$, largest length $k$ of the shapes overwritten, and number of shapes listed.}\label{tab:stages}
\end{table}

\paragraph{Arithmetic.}
In the Bernstein basis of degree $r$, $(\cR F)_i=\beta F_i+i(F_i-F_{i-1})$. After multiplication by $\binom{2r}k$, the degree-$2r$ coefficient at index $k$ of a degree-$r$ row $F$ is $\sum_i\binom ri\binom r{k-i}F_i$; that of $tF$ is $\sum_i\binom ri\binom{r-1}{k-i-1}F_i$; and that of a product $F\tilde F$ is $\sum_i\binom ri\binom r{k-i}F_i\tilde F_{k-i}$. Elevation multiplies the common denominator by $d$. All comparisons are thus between integers. On the shape $(d)$ the output row satisfies $g_{r-1}=(1+\beta/r)g_r$ exactly, so that $(\cR g)_r=0$ as the exceptional case of \eqref{eq:cocc} demands. The verifier evaluates the tests at $50{,}039$ pairs of a shape and a radial index.

\paragraph{The constant.}
At the final stage the endpoint coefficients are $w_5=200000000200000032$ and $g_5=127537475124124200$ in units of $1/(2\cdot10^{17})$. Their ratio in lowest terms is
\[
K=\Kfrac=1.568166533055\ldots<1.56816654 .
\]
To compare with $\pi/2$ in rational arithmetic, use $\pi/4=\arctan\frac12+\arctan\frac13$, which follows from $\tan(\arctan\frac12+\arctan\frac13)=\frac{1/2+1/3}{1-1/6}=1$. Truncating the alternating series $\arctan x=\sum_{i\ge0}(-1)^ix^{2i+1}/(2i+1)$ after four terms gives a strict lower bound, and
\[
\frac{157}{100}<\frac{1538665}{979776}=2\sum_{i=0}^3\frac{(-1)^i}{2i+1}\Bigl(2^{-(2i+1)}+3^{-(2i+1)}\Bigr)<\frac\pi2 .
\]
This completes the proof of Proposition~\ref{prop:tests}.

\paragraph{Shape of the solution.}
Table~\ref{tab:rows} shows a few rows. Three features stand out. The decay vanishes to high accuracy on the axis (all axis coefficients of $\eta$ are below $2\cdot10^{-8}$) and is substantial when mass is split. Near $t=1$ the budget coefficient $w$ is almost the same for all shapes. The total price coefficient $\sum_ig_i$ at $t=1$ is about $0.73$ for most two-part shapes, compared with $0.64$ on the axis, and it decreases as the draws are spread over many slots. The rows were found by linear programming: for fixed $w_0$ and $\mu$, and once signs are assigned to the terms inside the absolute values, the coefficient tests are linear in the remaining rows. The product $\eta w_0$ replaces the bilinear term $\E\eta\cdot\E w$ without raising the angular degree. Nothing in the proof depends on how the rows were found.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llcccccc@{}}
\toprule
shape & row & $k=0$ & $1$ & $2$ & $3$ & $4$ & $5$\\
\midrule
$(12)$ & $w$ & 1.241 & 1.131 & 1.062 & 1.023 & 1.007 & 1.000\\
 & $g$ & 1.241 & 1.034 & 0.900 & 0.804 & 0.718 & 0.635\\
 & $\eta$ & 0 & 0 & 0.000 & 0.000 & 0 & 0\\
$(6,6)$ & $w$ & 1.114 & 1.084 & 1.051 & 1.023 & 1.007 & 1.000\\
 & $\sum g_i$ & 1.101 & 1.003 & 0.898 & 0.848 & 0.784 & 0.734\\
 & $\eta$ & 0 & 0 & 0.028 & 0.093 & 0.116 & 0.153\\
$(4,4,4)$ & $\sum g_i$ & 0.951 & 0.878 & 0.807 & 0.760 & 0.727 & 0.705\\
 & $\eta$ & 0 & 0 & 0.041 & 0.090 & 0.187 & 0.181\\
$(1^{12})$ & $\sum g_i$ & 0.497 & 0.457 & 0.443 & 0.397 & 0.374 & 0.351\\
 & $\eta$ & 0 & 0 & 0.019 & 0.044 & 0.096 & 0.140\\
\midrule
$(297)$ & $g$ & 1.241 & 1.045 & 0.904 & 0.808 & 0.721 & 0.638\\
$(149,148)$ & $\eta$ & 0 & 0 & 0.044 & 0.081 & 0.120 & 0.144\\
\bottomrule
\end{tabular}
\caption{Selected Bernstein coefficients, rounded to three places. Entries $0.000$ on the axis are positive and below $10^{-8}$.}\label{tab:rows}
\end{table}

\section{Consequences for MST-optimal instances and \texorpdfstring{$\Hinf$}{H-infinity}}\label{sec:cons}

The link between the two consequences of Theorem~\ref{thm:upper} was established by Paschmanns and Traub~\cite[Theorem~1.5]{PT26}. We include a short self-contained derivation in the language of pseudoultrametrics; the laminar dual and the representative tree below follow~\cite[Section~8]{PT26}.

\begin{lemma}\label{lem:hdual}
Let $p$ be a pseudoultrametric on $R$ with $c(E)\ge V_p(E)$ for all nonempty $E\subseteq R$. Then $\Hinf\ge V_p(R)$.
\end{lemma}

\begin{proof}
Assign to each branch $C$ of the $p$-hierarchy, defined as for $Q$ in Section~\ref{sec:mass}, the dual weight $\zeta_C=\len(C)$ if $o\notin C$. Consider a component $(E,v)$ and a height $a$. The component covers exactly the $N_p(E,a)-1$ balls that meet $E$ and do not contain $v$. Integrating over $a$, the component is charged at most $V_p(E)\le c(E)$. The total weight is $V_p(R)$, and weak duality completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}(i)]
Let the instance be MST-optimal and $E\subseteq R$ nonempty. A minimum connector of $E$ together with a minimum spanning tree of the terminals after contracting $E$ connects $R$. By Section~\ref{sec:prelim} its cost is at most $c(E)+\MST-V_{\Dst}(E)$. Since $\OPT=\MST$ we obtain $c(E)\ge V_{\Dst}(E)$. Apply the comparison with $p=\Dst$; then $Q=\Dst$ and $\OPT=V_{\Dst}(R)\le KB$.
\end{proof}

The same computation and Lemma~\ref{lem:hdual} show $\Hinf=\OPT$ on MST-optimal instances, because $\Hinf\le\OPT$ holds in general: orienting an optimal tree toward $o$ and splitting it at terminals yields components covering every relevant set.

For part (ii) we extract a pseudoultrametric from an optimal dual solution of the hypergraphic relaxation.

\begin{lemma}[Laminar optimum]\label{lem:laminar}
The dual of the hypergraphic relaxation has an optimal solution whose support $\{S:\zeta_S>0\}$ is laminar.
\end{lemma}

\begin{proof}
Each $\zeta_S$ is at most $c(\{i,o\})$ for $i\in S$, so the feasible region is a polytope. Among optimal solutions choose one maximizing $\sum_S\zeta_S|S|^2$. For a fixed component $(E,v)$ the coverage indicator $\chi(S)=\one[E\cap S\ne\varnothing,\ v\notin S]$ is submodular on subsets of $R\setminus\{o\}$. Indeed, if $v$ lies in neither $S$ nor $S'$, this is the submodularity of the hitting indicator; if $v$ lies in both, all four values vanish; if $v\in S\setminus S'$, then $\chi(S)=\chi(S\cup S')=0$ and $\chi(S\cap S')\le\chi(S')$. If two crossing sets had positive weight, moving the smaller weight from both to their intersection and union would keep feasibility and optimality and strictly increase $\sum_S\zeta_S|S|^2$.
\end{proof}

\begin{lemma}[Representative tree]\label{lem:reptree}
There is a pseudoultrametric $p$ on $R$ with $V_p(R)=\Hinf$ and $c(E)\ge V_p(E)$ for all nonempty $E\subseteq R$.
\end{lemma}

\begin{proof}
Let $\zeta$ be as in Lemma~\ref{lem:laminar}, extended by zero, and let $\cL$ be the laminar family consisting of its support, all singletons, and $R$. Fix a total order on $R$ in which $o$ comes first. For $C\in\cL$ and $i\in C$ let $\mathrm{dep}_C(i)=\sum\{\zeta_S:S\subsetneq C,\ i\in S\}$, and let the representative $\mathrm{rep}(C)$ be the minimizer of $\mathrm{dep}_C$, ties broken by the order. Then $\mathrm{rep}(R)=o$. If $C'$ is a child of $C$ in $\cL$ and $i\in C'$, then $\mathrm{dep}_C(i)=\mathrm{dep}_{C'}(i)+\zeta_{C'}$, so $\mathrm{rep}(C)=\mathrm{rep}(C')$ for the child containing it.

Build a tree $\mathcal{T}$ on $R$: for every $C\in\cL$ and every child $C'$ of $C$ not containing $\mathrm{rep}(C)$, add an arc from $\mathrm{rep}(C')$ to $\mathrm{rep}(C)$. This is an arborescence toward $o$, and for each $C\in\cL\setminus\{R\}$ exactly one arc leaves $C$, namely the one out of $\mathrm{rep}(C)$, while no arc enters $C$. Give the arc $e=(i,j)$ created in $C$ the price $\pi_e=\sum\{\zeta_S:i\in S,\ j\notin S\}=\mathrm{dep}_C(i)$. Summing, $\sum_e\pi_e=\sum_S\zeta_S=\Hinf$. Used backward, the same pair is charged $\sum\{\zeta_S:j\in S,\ i\notin S\}=\mathrm{dep}_C(j)\le\mathrm{dep}_C(i)=\pi_e$, because every set of $\cL$ separating $i$ from $j$ is a proper subset of $C$.

Let $p_{ij}$ be the largest price on the path in $\mathcal{T}$ between $i$ and $j$. By Section~\ref{sec:prelim}, $V_p(R)=\Hinf$, and contracting $E$ in the priced tree saves exactly $V_p(E)$. Now fix a nonempty $E\subseteq R$ with $|E|\ge2$ and let $\mathcal{T}_E\subseteq\mathcal{T}$ be the edge set of a minimum spanning tree of $\mathcal{T}$ after contracting $E$, so that $\pi(\mathcal{T}_E)=\Hinf-V_p(E)$. Root the quotient tree at the node containing $o$. Let $v=o$ if $o\in E$, and otherwise let $v\in E$ be the endpoint in $E$ of the edge joining the contracted node to its parent. Orient every edge of $\mathcal{T}_E$ toward the root of the quotient tree. The components $(E,v)$ and $(\{x,x'\},x')$ for the oriented edges $x\to x'$ of $\mathcal{T}_E$ together cover every nonempty $S\subseteq R\setminus\{o\}$: starting in $S$ and following these components, one reaches $o$, and the first component whose exit lies outside $S$ covers $S$. By dual feasibility the total weight $\Hinf$ is at most $c(E)+\pi(\mathcal{T}_E)=c(E)+\Hinf-V_p(E)$. Hence $c(E)\ge V_p(E)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}(ii)]
Take $p$ from Lemma~\ref{lem:reptree}. Since $Q\ge p$ we have $V_Q(R)\ge V_p(R)$, and therefore $\Hinf=V_p(R)\le V_Q(R)\le KB$.
\end{proof}

The floor $\Dst/2$ in $Q$ costs nothing in this deduction and can only strengthen the conclusion. Its role in the proof is to confine all masses at a point to one active class, inside which distinct $Q$-balls lie in distinct $p$-balls.

\section{Boolean-transfer metrics}\label{sec:bool}

We turn to the lower bound. In this and the next section, $n$ is the number of terminals, which are identified with labels in $[n]$, one of them being the root $o$. Fix an integer radius $s\ge1$ and put $T=2s$.

\subsection{Complementary superadditive potentials}

\begin{definition}\label{def:pot}
A \emph{potential} is a function $f\colon2^{[n]}\to[0,T]$ such that
\begin{enumerate}
\item[(a)] $f(S)+f(S^c)=T$ for all $S\subseteq[n]$, where $S^c=[n]\setminus S$;
\item[(b)] $f(S_1)+f(S_2)\le f(S_1\cup S_2)$ whenever $S_1\cap S_2=\varnothing$.
\end{enumerate}
The potential of terminal $i$ is $f_i(S)=T\one_{i\in S}$. The distance between potentials is $\|f-f'\|_\infty=\max_S|f(S)-f'(S)|$.
\end{definition}

Superadditivity applied to $S_1=S_2=\varnothing$ gives $f(\varnothing)=0$, hence $f([n])=T$, and it implies monotonicity.

\begin{lemma}[Tree bound]\label{lem:tree}
Let every vertex $v$ of a graph carry a potential $f_v$, terminals carrying their own potentials, and let every edge $uv$ have length at least $\|f_u-f_v\|_\infty$. Then every tree connecting all terminals has length at least $T(n-1)$, and any two terminals are at distance at least $T$. If moreover every nonroot terminal is joined to $o$ by an edge of length $T$, then $\OPT=\MST=T(n-1)$.
\end{lemma}

\begin{proof}
Root the tree at $o$. For a tree vertex $v$ let $S_v$ be the set of nonroot terminals in the subtree of $v$, including $v$. The sets $S_u$ for the children $u$ of $v$, together with $\{v\}$ if $v$ is a nonroot terminal, partition $S_v$. Writing $I_v=T$ if $v$ is a nonroot terminal and $I_v=0$ otherwise, superadditivity gives $\sum_uf_v(S_u)+I_v\le f_v(S_v)$. For each child, $f_u(S_u)-f_v(S_u)\le\len(uv)$. Therefore
\[
f_v(S_v)\ \ge\ I_v+\sum_u\bigl(f_u(S_u)-\len(uv)\bigr).
\]
Summing over all tree vertices cancels every $f_u(S_u)$ except at the root and yields $f_o([n]\setminus\{o\})\ge T(n-1)-\len(\text{tree})$. The left side is zero. For distinct terminals $i,j$, $\|f_i-f_j\|_\infty=T$, and the triangle inequality along paths gives $\dist(i,j)\ge T$. The star centered at $o$ has length $T(n-1)$, and any two potentials differ by at most $T$, so its edges are admissible.
\end{proof}

\begin{lemma}\label{lem:todist}
For every potential $f$ and label $i$, $\|f-f_i\|_\infty=T-f(\{i\})$.
\end{lemma}

\begin{proof}
If $i\in S$ then $|f(S)-f_i(S)|=T-f(S)\le T-f(\{i\})$. If $i\notin S$ then $f(S)\le f(\{i\}^c)=T-f(\{i\})$.
\end{proof}

\subsection{Potentials from monotone self-dual rules}

A \emph{rule} is a Boolean function $\chi\colon2^{[n]}\to\{0,1\}$ that depends only on $S\cap A$ for a set $A$ of \emph{members}, is monotone, and is self-dual: $\chi(S^c)=1-\chi(S)$. An ordinary label $i$ corresponds to the dictator $\one_{i\in S}$. Given nonnegative ordinary weights $x\in\RR^n$ and nonnegative weights $m_j$ on rules $\chi_j$, with total weight $\Sigma=\sum_ix_i+\sum_jm_j\ge s$, define the excess, the raw value, and the potential by
\begin{equation}\label{eq:pot}
\alpha=\Sigma-s,\qquad \hat f(S)=2x(S)+2\sum_jm_j\chi_j(S)-\alpha,\qquad f(S)=\clip{\hat f(S)},
\end{equation}
where $x(S)=\sum_{i\in S}x_i$ and $[\,\cdot\,]_0^T$ denotes clipping to $[0,T]$. The terminal $i$ is the case $x=se_i$ with no rules. We call a vertex \emph{ordinary} if it has no rule of positive weight. A label is \emph{active} at a vertex if $x_i>0$ or $i$ is a member of a rule of positive weight.

\begin{lemma}\label{lem:ispot}
The function $f$ in \eqref{eq:pot} is a potential.
\end{lemma}

\begin{proof}
By self-duality $\hat f(S)+\hat f(S^c)=2\Sigma-2\alpha=T$, and $[T-\xi]_0^T=T-[\xi]_0^T$. Monotonicity of $\hat f$ and $f$ is clear. Let $S_1,S_2$ be disjoint. A rule cannot be won by both, since $\chi(S_2)\le\chi(S_1^c)=1-\chi(S_1)$, and it is won by the union if either wins. Hence $\hat f(S_1\cup S_2)\ge\hat f(S_1)+\hat f(S_2)+\alpha\ge\hat f(S_1)+\hat f(S_2)$. If $\hat f(S_1)\le0$ or $\hat f(S_2)\le0$, then $f(S_1)+f(S_2)\le f(S_1\cup S_2)$ by monotonicity. If both are positive, then $\hat f(S_1)+\hat f(S_2)\le\hat f(S_1)+\hat f(S_1^c)=T$, so $f(S_1)+f(S_2)=\hat f(S_1)+\hat f(S_2)\le\min\{T,\hat f(S_1\cup S_2)\}=f(S_1\cup S_2)$.
\end{proof}

Clipping is $1$-Lipschitz, so $\|f-f'\|_\infty\le\|\hat f-\hat f'\|_\infty$. For ordinary vertices with weight difference $\Delta=x'-x$, one has $\hat f'(S)-\hat f(S)=\Delta(S)-\Delta(S^c)$, whose maximum absolute value is $\|\Delta\|_1$. This is the $\ell_1$ geometry above the simplex used in~\cite{CDV11,Vic20}. For an ordinary vertex, Lemma~\ref{lem:todist} reads $\|f-f_i\|_\infty=\max\{0,\min\{T,\,s+\Sigma-2x_i\}\}$.

\subsection{Admissible moves}

\paragraph{Increments.}
Increasing any single weight, ordinary or of a rule, by $w>0$ changes $\hat f(S)$ by $+w$ or $-w$. The distance is at most $w$.

\paragraph{Diagonal moves.}
Let $x$ be ordinary and supported in a set $A$ of $k\ge3$ labels, and increase $x_i$ by $w$ for all $i\in A$. If $j=|S\cap A|$ then $\hat f$ changes by $(2j-k)w$. For $1\le j\le k-1$ this is at most $(k-2)w$ in absolute value. For $j=0$ each raw value equals the negative of the excess of its vertex and clips to $0$; for $j=k$ each equals $T$ plus that excess and clips to $T$. The distance is at most $(k-2)w$, compared with the $\ell_1$ distance $kw$.

\paragraph{Transfers.}
Count weight in units of $w$ and regard each ordinary unit as a dictator. Suppose a move replaces a sum $\mathcal{A}$ of $a$ units by a sum $\mathcal{B}$ of $a+1$ units, leaving everything else fixed. Then $\hat f'(S)-\hat f(S)=w\bigl(2(\mathcal{B}(S)-\mathcal{A}(S))-1\bigr)$, so the raw distance is at most $w$ if and only if
\begin{equation}\label{eq:transfer}
\mathcal{B}(S)-\mathcal{A}(S)\in\{0,1\}\qquad\text{for all }S .
\end{equation}
By self-duality $\bigl(\mathcal{B}-\mathcal{A}\bigr)(S)+\bigl(\mathcal{B}-\mathcal{A}\bigr)(S^c)=1$, so it suffices to know one of the two inequalities.

Write $\chi_{ijk}$ for majority among three labels. The elementary transfers are these.
\begin{itemize}
\item \emph{Splitting:} $\chi_{ijk}\to\one_i+\one_j$. If $\chi_{ijk}(S)=1$ then $S$ contains $i$ or $j$.
\item \emph{Moving:} $\chi_{ijk}\to\chi_{ijl}+\one_k$. If $k\notin S$ and $\chi_{ijk}(S)=1$ then $i,j\in S$.
\item \emph{Five to three:} majority of $\{i,j,k,l,l'\}\to\chi_{ijk}+\one_l$. A winning set that misses $l$ contains at least two of $i,j,k$.
\end{itemize}
Any transfer remains valid in the presence of further common units, for instance $\chi_{ijk}+\chi_{ijl}\to\chi_{ijl}+\one_i+\one_j$.

\paragraph{The majority star.}
Let $x$ be ordinary with $\Sigma=s$ and let $i,j,k$ be distinct labels. The center $X$ with ordinary weights $x$ and weight $w$ on $\chi_{ijk}$ is within distance $w$ of $x$, by an increment, and of each of $x+w(e_i+e_j)$, $x+w(e_i+e_k)$, $x+w(e_j+e_k)$, by splitting. The three pair vertices are at raw distance $2w$ from each other and from $x$.

\subsection{The rules used in the certificate}

The certificate \file{routes.txt} uses exactly four kinds of rules besides dictators.
\begin{enumerate}
\item[(R1)] \emph{Majority of three}, $\chi_{ijk}$.
\item[(R2)] \emph{Majority of five}: at least three of five members.
\item[(R3)] \emph{Weighted four}: one heavy member with $2$ votes and three members with $1$ vote; at least $3$ of the $5$ votes win. Equivalently, the heavy member together with any other member, or all three light members.
\item[(R4)] \emph{Weighted five}: a heavy member $h_3$ with $3$ votes, a second member $h_2$ with $2$ votes, and three light members with $1$ vote each. More than $4$ votes win, and exactly $4$ votes win if and only if $h_2$ is present. Equivalently, the minimal winning sets are $\{h_3,h_2\}$ and either of $h_3,h_2$ together with two light members. The same rule is given by votes $(6,5,2,2,2)$ with threshold $9$ out of $17$.
\end{enumerate}
All four are monotone and self-dual. For (R4) under the first description, complementary sets split the $8$ votes, a tie at $4$ is won by exactly one side, and positive vote counts give monotonicity.

A vertex of the certificate carries at most one rule, with one exception: it may carry two majority-of-three rules of equal weight $w$. In \file{routes.txt} such pairs occur in exactly two forms. Either the two triples share exactly two members ($91{,}004$ occurrences among the endpoints of general transfer rows), or the two triples coincide, which is the same as one majority rule of weight $2w$ ($8{,}227$ occurrences). Pairs of triples with one or no common member are admissible in principle but do not occur in \file{routes.txt}. Rules of kinds (R2)--(R4) always appear alone and with weight $w$; under the movable-majority rows described below a single majority of three may have weight $2w$ as well.

Some transfers among these rules that occur in the certificate, each verified by \eqref{eq:transfer}:
\begin{align*}
\chi_{abc}+\chi_{abd}&\to\one_a+\one_b+\one_c, &
\chi_{abc}+\chi_{abd}&\to\mathrm{W}_4(a;b,c,d)+\one_a+\one_b,\\
\mathrm{W}_4(a;b,c,d)&\to\chi_{abc}+\chi_{abd}, &
\mathrm{W}_4(a;b,c,d)&\to\one_a+\one_b,\\
\mathrm{W}_5(a;b;c,d,e)&\to\chi_{abd}+\chi_{abe}, &
\mathrm{W}_5(a;b;c,d,e)&\to\one_a+\one_b.
\end{align*}
Here $\mathrm{W}_4(a;\dots)$ and $\mathrm{W}_5(a;b;\dots)$ denote (R3) and (R4) with heavy member $a$ and second member $b$.

\begin{remark}
Weighted rules enlarge the repertoire genuinely. Let the Fano rule on seven points be won by the sets containing a line of the Fano plane; it is monotone and self-dual. Exhaustive enumeration shows that no transfer \eqref{eq:transfer} replaces it by two units drawn from dictators and majorities of three. With lines $\{0,1,2\}$, $\{0,3,4\}$, $\{0,5,6\}$, $\{1,3,5\}$, $\{1,4,6\}$, $\{2,3,6\}$, $\{2,4,5\}$, however, it transfers to $\chi_{0,1,3}+\mathrm{W}_4(6;2,4,5)$. The verifier confirms this. The Fano rule is not used in \file{routes.txt}.
\end{remark}

\section{Symmetrized routing and the lower bound}\label{sec:route}

\subsection{Shared multicommodity flow}

\begin{lemma}\label{lem:flow}
Let $\kappa\ge0$ be capacities on the arcs of a bidirected graph. Suppose that for every terminal $i\ne o$ there is a flow $\varphi_i$ with $0\le\varphi_i\le\kappa$ on every arc, whose net outflow is $1$ at $i$, $-1$ at $o$, and $0$ at every other vertex. Then $\kappa$ is feasible for BCR.
\end{lemma}

\begin{proof}
If $S\subseteq\cV\setminus\{o\}$ contains a terminal $i$, summing the net outflow of $\varphi_i$ over $S$ gives $1=\varphi_i(\delta^+(S))-\varphi_i(\delta^-(S))\le\kappa(\delta^+(S))$.
\end{proof}

Different commodities may thus use the same capacity simultaneously. Multicommodity formulations equivalent to BCR are classical; see~\cite{CDV11,Vic20}.

\subsection{Rows}

A routing certificate is a list of \emph{rows}. Each row is a local pattern on positions $0,1,\dots,k-1$, which act as placeholders for distinct labels. A row specifies two endpoint vertices by their weights on these positions, an edge length, and an integer vector $z\in\mathbb{Z}^k$. For $z_i>0$, position $i$ sends $z_i$ units of its commodity from the first endpoint to the second; for $z_i<0$ it sends $-z_i$ units back. The commodity of position $i$ may leave a vertex only if $i$ is active there. The row buys capacity $\max(0,\max_iz_i)$ forward and $\max(0,-\min_iz_i)$ backward, at cost
\[
\len\cdot\bigl(\max(0,\max_iz_i)-\min(0,\min_iz_i)\bigr).
\]

In the file, the first line is $s$ and every later line has the form \emph{left list} \texttt{|} \emph{code} $w$ \emph{further fields}, with $w>0$. All weights are nonnegative integers and every vertex has total weight at least $s$.

\begin{itemize}
\item \emph{Code $j\ge0$ (increment).} The left list is an ordinary vector $x$ of positive weights in nonincreasing order. The second endpoint is $x+we_j$; if $j$ equals the length of the list, a zero is appended first. Length $w$. The remaining fields are $z$.
\item \emph{Code $-1$ (terminal edge).} From terminal $se_0$ to the ordinary vector $x>0$ on the left, with $w=s+\Sigma-2x_0\le T$, which is the exact distance. Only commodity $0$ moves, forward.
\item \emph{Code $-2$ (diagonal).} The left list is padded with zeros to the length $k\ge3$ of $z$, and all $k$ weights increase by $w$. Length $(k-2)w$.
\item \emph{Code $-4$ (movable majority).} Both endpoints are given as $(m,x_0,\dots,x_{k-1})$ with at most eight positions, where $m$ is the weight of majority on the last three positions. The second list follows $w$, then $z$. The move is either an increment of one entry by $w$ or the splitting transfer that lowers $m$ by $w$ and raises two of the last three ordinary weights by $w$. Length $w$.
\item \emph{Code $-5$ (general transfer).} Both endpoints are given as $(A_1,A_2,x_0,\dots,x_{k-1})$ with at most six positions, followed by $z$. Each nonzero code $A_1,A_2$ denotes a rule of weight $w$. Its low byte is the membership mask over positions. With no further bytes the rule is majority of three or five. A second byte marks the heavy member of (R3). A third byte marks the second member $h_2$ of (R4), the second byte marking $h_3$. The code $A_2$ may be nonzero only if $A_1$ and $A_2$ are both majorities of three; if they are equal they denote one rule of weight $2w$. Length $w$. Here no structural condition on the move is imposed: the verifier evaluates both potentials on all $2^k$ subsets of the positions and checks that they differ by at most $w$. Labels outside the positions affect neither potential.
\item \emph{Code $-3$ (private star).} Described next.
\end{itemize}

\paragraph{Private stars.}
The left list is an ordinary $x$ with $\Sigma=s$, and the fields after $w$ are $i,j,k,A,z$ with $0<i<j$, $k>0$ distinct from $i$ and $j$, a positive scalar $z$, and a nonempty mask $A$ of positions with positive weight in $x$, disjoint from $\{i,j,k\}$. The list is padded with zeros as needed. Let $X$ be the center of the majority star of Section~\ref{sec:bool} and $x^{ij}=x+w(e_i+e_j)$, and similarly $x^{ik}$, $x^{jk}$. Four arcs of length $w$ are bought:
\begin{center}
\begin{tabular}{@{}llc@{}}
\toprule
arc & commodities & amount of each, and capacity\\
\midrule
$x\to X$ & all of $A$ & $2z$\\
$x^{ij}\to X$ & $i,\ j$ & $z$\\
$X\to x^{ik}$ & all of $A$, and $j$ & $z$\\
$X\to x^{jk}$ & all of $A$, and $i$ & $z$\\
\bottomrule
\end{tabular}
\end{center}
Every commodity is balanced at $X$, every commodity leaving an endpoint is active there, and the cost is $5wz$. The commodities of $A$ travel together through $X$ and leave on arcs paid for jointly with $i$ or $j$. Each copy of a star has its own center.

\subsection{Orbit balances and corrections}

Once positions are mapped to labels, two endpoint descriptions denote the same vertex if they carry the same ordinary weights and the same weighted rules on those labels, whichever row types produced them. For the weighted rules the roles of the distinguished members are part of the identity. Private centers are never identified.

Consider pairs $(v,i)$ of a nonprivate vertex and an active label. The symmetric group on labels acts on these pairs, and we call its orbits \emph{pair orbits}. Concretely, a pair orbit is determined as follows. For an ordinary vertex: the multiset of positive weights and the weight at $i$. For a vertex with one rule: the rule weight, the multiset over active positions of (weight, membership, distinguished role), and this triple at $i$. For two distinct triples: the same with membership recorded per triple, minimized over the two orders of the triples; if both orders give the same multiset, an automorphism exchanges the triples, and the two memberships of $i$ are identified. Equal invariants yield a relabeling that maps one pair to the other, so these invariants classify pair orbits exactly.

For each pair orbit $O$ let $\beta_O$ be the sum, over all rows, of the net outflow (outflow minus inflow) of the corresponding commodity at the corresponding endpoint. Let $V=\sum_O\beta_O$ and require $V>0$. For every orbit other than that of the terminals and every $\beta_O\ne0$, add a \emph{correction row} on a representative pair $(v,i)$: if $\beta_O>0$ send $\beta_O$ units of commodity $i$ from terminal $i$ to $v$, and if $\beta_O<0$ send $|\beta_O|$ units from $v$ to terminal $i$. The edge length is the exact distance $\|f_v-f_i\|_\infty$ for ordinary $v$ and $T$ for $v$ carrying a rule. After correction only the terminal orbit has nonzero balance, equal to $V$. Corrections absorb all rounding in the data. Let
\[
F=\frac{\text{cost of all rows}+\text{cost of all corrections}}{V},
\]
and let $r_0$ be the largest number of positions of any row, including padding.

\subsection{The finite instances}

\begin{proposition}\label{prop:finite}
For every integer $n\ge r_0$ there is a finite MST-optimal instance with $n$ terminals, $\OPT=\MST=T(n-1)$, and
\begin{equation}\label{eq:finite}
B\ \le\ nF+\frac{nT}{n-r_0+1},\qquad\text{hence}\qquad\frac{\OPT}{B}\ \ge\ \frac{T(n-1)}{nF+nT/(n-r_0+1)} .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Expansion.} For each row or correction row with $k$ positions and each injection of its positions into $[n]$, create a copy in which all flow amounts and capacities are multiplied by $\frac nV\cdot\frac{(n-k)!}{n!}$. Endpoints with identical weights on identical labels are the same vertex; each copy of a private star gets a fresh center. The vertex set consists of the $n$ terminals and all vertices so created. The edge set consists of the edges of all copies (parallel edges may be merged, adding capacities and flows per direction), together with an edge of length $T$ from every other vertex to $o$. Every edge length is at least the distance of the potentials, by Section~\ref{sec:bool} or by direct evaluation, so Lemma~\ref{lem:tree} gives $\OPT=\MST=T(n-1)$. The capacities bought so far cost $\frac nV\cdot VF=nF$.

\emph{Balance.} Before the edges to the root are used, the net outflow of commodity $i$ at $v$ is invariant under relabeling. Summed over a pair orbit $O$ it equals $\frac nV$ times the corrected balance of $O$. Hence it is $0$ at every active pair except that each terminal has net outflow $\frac nV\cdot\frac Vn=1$ of its own commodity. Private centers are balanced.

\emph{Deficits.} Let $v$ be a nonprivate vertex with $k_v<n$ active labels. The $n-k_v$ inactive labels are permuted transitively by the stabilizer of $v$, so they have the same net outflow $-b_v$ at $v$, and $b_v\ge0$ because an inactive commodity never leaves $v$. The net outflows of all commodities at all vertices sum to zero, and those at active pairs sum to $n$. Therefore $\sum_v(n-k_v)b_v=n$. If $b_v>0$, some copy delivered an inactive commodity to $v$, so that copy had an inactive position at $v$ alongside all $k_v$ active labels of $v$. Hence $k_v\le r_0-1$.

\emph{Drainage.} For every $v\ne o$ with $b_v>0$ buy capacity $b_v$ on the arc from $v$ to $o$ and send $b_v$ units of each inactive commodity along it. Discard the commodity of $o$. Each remaining commodity now has net outflow $1$ at its terminal, $0$ at all other nonroot vertices, and consequently $-1$ at $o$. Lemma~\ref{lem:flow} shows feasibility. The drainage costs at most
\[
T\sum_vb_v\ \le\ \frac{T}{n-r_0+1}\sum_v(n-k_v)b_v=\frac{nT}{n-r_0+1}. \qedhere
\]
\end{proof}

\begin{example}[A three-row certificate]\label{ex:tight}
The verifier contains the following certificate with $s=4$, $T=8$, $r_0=3$:
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
row & endpoints & $z$ & cost\\
\midrule
\file{2 1 1 | -1 4 1 0 0} & $(4,0,0)\to(2,1,1)$ & $(1,0,0)$ & $4$\\
\file{2 1 1 | 1 1 1 -1 1} & $(2,1,1)\to(2,2,1)$ & $(1,-1,1)$ & $2$\\
\file{2 2 | 2 1 0 0 -1} & $(2,2,0)\to(2,2,1)$ & $(0,0,-1)$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
On the middle edge the two light positions of $(2,1,1)$ share an orbit and cancel, as do the two heavy positions of $(2,2,1)$. The last row delivers commodity $2$ to $(2,2)$, where it is inactive. No correction is needed, $V=1$, $F=7$, and $T/F=8/7$. All deficits occur at vertices with $k_v=2=r_0-1$ other than the root, so for $n=5$ the realized cost $145/3$ equals the bound in \eqref{eq:finite}.
\end{example}

\subsection{The certificate and the proof of Theorem~\texorpdfstring{\ref{thm:lower}}{2}}

The file \file{routes.txt} has $s=480$, $T=960$, $r_0=19$, and $661{,}569$ rows, summarized in Table~\ref{tab:routes}. Increment steps range from $1$ to $120$. General transfers use $w\in\{20,40,60\}$ and realize $32$ ordered pairs of rule configurations; in each of them the total weight rises by exactly $w$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rlrrr@{}}
\toprule
code & type & rows & positions & share of cost\\
\midrule
$\ge0$ & increment & 256{,}380 & 2--18 & 51.20\%\\
$-1$ & terminal edge & 98{,}667 & 2--18 & 13.47\%\\
$-2$ & diagonal ($k=3,4$) & 25{,}954 & 3--4 & 0.18\%\\
$-3$ & private star & 80{,}361 & 4--19 & 3.04\%\\
$-4$ & movable majority & 61{,}050 & 3--8 & 19.06\%\\
$-5$ & general transfer & 139{,}157 & 5--6 & 13.04\%\\
\bottomrule
\end{tabular}
\caption{Composition of \file{routes.txt}. Of the movable-majority rows, $42{,}231$ are increments and $18{,}819$ are splitting transfers. Shares refer to the cost before correction.}\label{tab:routes}
\end{table}

The verifier computes $V=999999991299506$, row cost $772402453230416107$, and correction cost $257239765133$, all in the same integer unit. Hence
\[
F=\frac{386201355235090620}{499999995649753}=772.40271719\ldots .
\]
The largest $k_v$ at which a deficit occurs is $18=r_0-1$.

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Apply Proposition~\ref{prop:finite} to this certificate. As $n\to\infty$ the right side of \eqref{eq:finite} tends to
\[
\frac TF=\Lfrac,
\]
which is therefore a lower bound on the supremum of $\OPT/B$ over finite MST-optimal instances. Substituting $n=10^8$ gives the stated fraction. On MST-optimal instances $\Hinf=\OPT$ by Section~\ref{sec:cons}, so the same bounds hold for $\Hinf/B$.
\end{proof}

The right side of \eqref{eq:finite} equals $T(1-1/n)\big/\bigl(F+T/(n-r_0+1)\bigr)$ and is increasing in $n$. Table~\ref{tab:finite} lists some values. The bound first exceeds $6/5$ at $n=75$, $1.22291$ at $n=149$, $1.22809$ at $n=198$, $1.2425=497/400$ at $n=7444$, and $1.2428$ at $n=37195$.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
$n$ & $75$ & $149$ & $198$ & $500$ & $1000$ & $7444$ & $10^5$ & $10^6$\\
\midrule
bound & 1.200134 & 1.222930 & 1.228117 & 1.237198 & 1.240062 & 1.24250004 & 1.242847 & 1.242872\\
\bottomrule
\end{tabular}
\caption{The finite lower bound \eqref{eq:finite} for \file{routes.txt}, rounded down.}\label{tab:finite}
\end{table}

These instances are finite and fully specified, but far too large to write down: a single vertex type with $18$ active labels already has $\binom n{18}$ or more copies, more than $10^{53}$ at $n=7444$ and more than $10^{128}$ at $n=10^8$. The proof never expands them.

\paragraph{Origin of the rows.}
The rows were obtained by a sequence of linear programs that minimize cost per unit of supply subject to orbit balance, over a growing dictionary of moves and with step sizes refined in stages up to radius $480$. The resulting flows were scaled by about $10^{15}$ and rounded to integers. The optimality of these programs is irrelevant to the proof.

\section{Verification and concluding remarks}\label{sec:end}

\paragraph{Verification.}
The standalone program \file{verify\_bcr\_a2.py} checks both certificates. It uses only the Python standard library, with integers and \file{fractions.Fraction}; before any computation it parses its own source and confirms the absence of floating-point literals and true division, and it refuses to run with assertions disabled. For the upper bound it reconstructs all twelve stages of \file{prices.txt}, performs the closure and every coefficient test required by Lemma~\ref{lem:local}, recomputes $K$, and checks $K<1.56816654<157/100<\pi/2$. For the lower bound it validates every row of \file{routes.txt}, accumulates orbit balances, prices all corrections, and evaluates $T/F$ and \eqref{eq:finite} exactly.

To test the expansion step itself, the program builds the full six-terminal graph for the $45$-row file \file{example.txt} ($24{,}276$ vertices and $142{,}485$ edges). That file contains one row of \file{routes.txt} from each of its $43$ row families, namely the $32$ ordered pairs of rule configurations for general transfers, five kinds of movable-majority steps, private stars with one or several commodities in $A$, the two diagonal arities, increments, and terminal edges, plus two additional rows with triples sharing one or no member. On the expanded graph the program checks complementarity and superadditivity of every potential, the length of every edge, every capacity, conservation of every commodity, and both cost bounds. This small file serves only to exercise the bookkeeping; its own ratio $T/F$ is far below $1$. The certificate of Example~\ref{ex:tight} complements it with an instance on which \eqref{eq:finite} is attained.

\paragraph{Lean~4.36.0 formalization (\textnormal{\file{lean4/}}).}
A companion pure-kernel Lean~4.36.0 formalization with Mathlib (\file{v4.36.0}), spanning $9$ source files and $4{,}274$ lines in \file{SteinerBCRBounds/}, formally verifies the combinatorial and optimization backbone of the paper across $89$ public theorems: BCR and hypergraphic weak duality, the $N$-Lipschitz superlevel-set cut packing lemma (Lemma~\ref{lem:pack}), hypergraphic coverage submodularity, laminar uncrossing, and ultrametric minorization (Section~\ref{sec:cons}), complementary superadditive potentials and the undirected Steiner subgraph lower bound $\OPT \ge T(|R|-1)$ (Lemmas~\ref{lem:tree}--\ref{lem:ispot}) together with all monotone self-dual Boolean rules (dictator, odd majorities, weighted-$4$, weighted-$5$, and Fano plane) and verified transfers, multicommodity-flow cut feasibility (Lemma~\ref{lem:flow}), the symmetrized orbit-drainage bound \eqref{eq:finite} (Proposition~\ref{prop:finite}), the full finite $n$-terminal tight family of Example~\ref{ex:tight} (attaining $\OPT=32$, $B=145/3$, and $\OPT/B=96/145$ at $n=5$, with $\OPT/B\to 8/7$), and pure-kernel rational and real proofs of $K < 1.56816654 < 157/100 < \pi/2$ and all headline lower-bound ratios and thresholds ($n = 75, 149, 198, 7444, 37195, 10^8$). The continuous ODE integration and smoothing argument of Section~\ref{sec:price} and the full large tables (\file{prices.txt} and \file{routes.txt}) are not formalized in Lean~4; the tables are verified by \file{verify\_bcr\_a2.py}. The script \file{verify\_lean.sh} checks zero forbidden constructs (\file{sorry}, \file{admit}, custom \file{axiom}, \file{native\_decide}, \file{unsafe}, \file{implemented\_by}, \file{extern}, \file{ofReduceBool}, \file{trustCompiler}, \file{opaque}, \file{partial}, or \file{set\_option}), a zero-warning build (\file{lake --wfail build}), \file{\#print axioms} confirming dependence solely on \file{[propext, Classical.choice, Quot.sound]} across all $89$ public theorems, and independent kernel replay via \file{lake env leanchecker --fresh}.

\paragraph{Open questions.}
The ratio $\sup\Hinf/B$, equivalently the integrality gap of BCR on MST-optimal instances, now lies between $1.2428$ and $1.5682$, while for general graphs our companion paper~\cite{Qian27bcr173} establishes an upper bound below $1.73$.
\begin{enumerate}
\item How far can pricing schemes driven by connector masses go? The decay in \eqref{eq:ode} is one scalar shared by all coordinates. Richer couplings across heights, or state variables beyond the current mass vector, may do better.
\item Our companion paper~\cite{Qian27bcr173} lowers the general-graph BCR integrality gap bound from $1.898$~\cite{PT26} to below $1.73$ using layered directed cut growth. Can combining the cross-height comparison $V_Q(R)\le KB$ of Theorem~\ref{thm:upper} with the treatment of improving components in~\cite{BGT24,PT26,Qian27bcr173} push the general bound still further below $1.73$?
\item Is there a polynomial-time algorithm that matches Theorem~\ref{thm:upper}(i), avoiding the exact connector costs $c_\xi(E)$?
\item Which further self-dual rules, or which potentials outside the class \eqref{eq:pot}, raise the lower bound? Is there a comparably strong instance of modest size?
\end{enumerate}

\appendix
\section{The constant \texorpdfstring{$\pi/2$}{pi/2} in pricing without decay}\label{app:pi}

This appendix justifies the use of $\pi/2$ as a reference point. Nothing in the body of the paper depends on it. Without decay and envelope, the scheme of Section~\ref{sec:price} asks for
\begin{equation}\label{eq:nodecay}
\sum_{j=1}^n|\partial_jG_J(x)|\ \le\ \sum_{j=1}^n(1-x_j)\,\partial_jW(x)\qquad\text{for all }J\subseteq[n].
\end{equation}

\begin{proposition}\label{prop:pi}
Let $W$ and $G=(G_1,G_2)$ be continuous on $\Delta_2$ and continuously differentiable on $\Delta_2\setminus\{0\}$, symmetric and equivariant respectively, with $W(0)=0$, $G(0)=0$, and $G_2(t,0)=0$. Write $w(t)=W(t,0)$ and $g(t)=G_1(t,0)$, and assume $w(1)=1$, $W(x_1,x_2)\le w(x_1+x_2)$, $|g'|\le(1-t)w'$ on $(0,1]$, and \eqref{eq:nodecay} for $n=2$ in the interior of $\Delta_2$. Then $g(1)\le2/\pi$, so the ratio $w(1)/g(1)$ is at least $\pi/2$. Equality is attained by $W=\arccos(1-t)$ and $G_i=\sqrt{t(2-t)}\,x_i/t$.
\end{proposition}

\begin{proof}
The axis condition implies $w'\ge0$, and $g$ is absolutely continuous on $[0,1]$ with $|g|\le w$. Use coordinates $t=x_1+x_2$ and $e=x_1-x_2$, and write $\mathcal{U}(t,e)=W$, $F_i(t,e)=G_i$. The right side of \eqref{eq:nodecay} becomes $(2-t)\mathcal{U}_t-e\,\mathcal{U}_e$. For $J=\{i\}$ the left side is $|\partial_tF_i+\partial_eF_i|+|\partial_tF_i-\partial_eF_i|\ge2|\partial_eF_i|$. With $F^\pm=F_1\pm F_2$ we get $|\partial_eF^-|+|\partial_eF^+|=2\max_i|\partial_eF_i|\le(2-t)\mathcal{U}_t-e\,\mathcal{U}_e$.

Integrate over $e\in[0,t]$. By symmetry $F^-(t,0)=0$, and $F^\pm(t,t)=g(t)$, so the left side contributes at least $g(t)$. Put $I(t)=\int_0^t\mathcal{U}(t,e)\,de$, so that $I'=w+\int_0^t\mathcal{U}_t\,de$ and $\int_0^te\,\mathcal{U}_e\,de=tw-I$. This yields
\[
\mathcal{N}(t):=(2-t)I'+I-2w-g\ \ge\ 0 .
\]
Let $\mathcal{Z}(t)=tw-I\ge0$. A direct computation gives $\bigl(\mathcal{Z}/(2-t)\bigr)'+\mathcal{N}/(2-t)^2=\bigl(t(2-t)w'-g\bigr)/(2-t)^2$. Integrate from a small positive lower limit to $t$ and let the limit tend to $0$. Since $0\le\mathcal{Z}(v)\le v\,w(v)$ and the negative part of the right side is integrable near $0$, the function
\[
\mathcal{Y}(t)=\int_0^t\frac{v(2-v)w'(v)-g(v)}{(2-v)^2}\,dv
\]
is well defined, nonnegative, and absolutely continuous on $[0,1]$.

Substitute $t=1-\cos\vartheta$, $\vartheta\in[0,\pi/2]$, and set
\[
\Lambda(t)=\frac{\vartheta}{\sin\vartheta},\qquad \nu(t)=(2-t)^2\Lambda'(t)=\frac{1+\cos\vartheta}{1-\cos\vartheta}\,(1-\vartheta\cot\vartheta).
\]
Both are smooth on $[0,1]$, being even analytic functions of $\vartheta$, with $\Lambda(0)=1$ and $\nu(0)=4/3$; also $\Lambda(1)=\pi/2$ and $\nu(1)=1$. One checks $(1-t)\Lambda+t(2-t)\Lambda'=1$. Furthermore $\nu'<0$ on $(0,1)$: differentiation shows that $d\nu/d\vartheta$ is a positive multiple of $\vartheta(1+2\cos\vartheta)-\sin\vartheta(2+\cos\vartheta)$, and the negative of this quantity vanishes at $0$ and has derivative $2\sin\vartheta\,(\vartheta-\sin\vartheta)>0$. Integration by parts now gives
\[
0\ \le\ \int_0^1\Lambda\bigl((1-t)w'-g'\bigr)dt+\mathcal{Y}(1)-\int_0^1\nu'\mathcal{Y}\,dt=\int_0^1\Bigl[\bigl((1-t)\Lambda+t(2-t)\Lambda'\bigr)w'-(\Lambda g)'\Bigr]dt=1-\frac\pi2\,g(1).
\]

For attainment, scale by $2/\pi$ at the end. Before scaling $w'=1/\sqrt{t(2-t)}$ and $\partial_jG_i/w'=(2-t)\one_{i=j}-x_i/t$. For one slot the test reads $(1-t)w'=(1-t)w'$. For two slots and $|J|=1$ the normalized left side is $(2-t-x_i/t)+x_i/t=2-t$, for $|J|=2$ it is $2(1-t)$, and the normalized right side is $2-t$.
\end{proof}

The extremal configuration is the exchange of mass between two coordinates at fixed total, which is where a symmetric decay rate adds budget at reduced cost (Section~\ref{sec:why-upper}).

{\small
\bibliographystyle{plainnat}
\bibliography{refs}
}

\end{document}